\documentclass[11pt,reqno]{amsart}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[final,expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Word maps and continuous conjugators},
  pdfauthor={Fereydoun Memarzanjany},
  pdfcreator={},
  pdfproducer={}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Lie}{\mathfrak{k}}
\newcommand{\AC}{\mathrel{\sim_{\mathrm{AC}}}}
\newcommand{\pairmove}{\mathrel{\sim_{\mathrm{p}}}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\U}{\mathrm{U}}
\newcommand{\bd}{\partial}
\newcommand{\ncl}[1]{\mathopen{\langle\!\langle}#1\mathclose{\rangle\!\rangle}}

\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Int}{int}
\DeclareMathOperator{\Map}{Map}
\DeclareMathOperator{\pr}{pr}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Wh}{Wh}
\DeclareMathOperator{\diag}{diag}

\title[Word maps and continuous conjugators]{Word maps and continuous conjugators}
\author{Fereydoun Memarzanjany}
\date{January 1, 2027}
\begin{document}

\begin{abstract}
Take $n\ge1$ words in the free group of rank $n$ and evaluate them on a nontrivial compact connected Lie group $K$. We prove that their tuple is Andrews--Curtis equivalent to the projections in the group of continuous maps $K^n\to K$ exactly when the simultaneous identity fibre consists of the identity alone. Smooth conjugators suffice. Passing this test for every such $K$ is equivalent to presenting a group without nontrivial finite quotients. Our proof classifies paired operations near regular central fibres and uses a boundary rotation to remove a homotopy obstruction. For connected Lie groups in general, a unimodular exponent matrix and the absence of nontrivial homomorphisms from the presented group to $K/Z(K)$ give a homotopy preserving the central stratum after free-word moves. We also distinguish frozen donors and explain the limits of descent to free groups.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $F_n$ be free on $x_1,\ldots,x_n$, with $n\ge1$. Suppose $R=(R_1,\dots,R_n)$ normally generates $F_n$. Can inversions, row products and conjugations in $F_n$ turn $R$ into the basis? This is the fixed-rank conjecture of Andrews and Curtis \cite[\S1, pp.~192--193]{AC1965}. The stable version also allows adding a fresh generator with itself as relator and undoing that step \cite[p.~192]{AC1965}. For the relation with $3$-deformations see the historical discussion in \cite[p.~4, before Lemma~2.1]{SC2026}, which credits Wright \cite{Wright1975} and refers to Hog-Angeloni and Metzler \cite[Theorem~2.4, p.~22]{HAM1993} for the case of a point.

For a group $\Gamma$ of weight $w(\Gamma)$, the least number of normal generators, consider normally generating $r$-tuples with $r\ge\max\{2,w(\Gamma)\}$. Borovik, Lubotzky and Myasnikov asked whether equivalence in the abelianization suffices for Andrews--Curtis equivalence in $\Gamma$ \cite[problem on p.~4 of the preprint]{BLM2005}. It does for finite groups \cite[Theorem~1.1]{BLM2005} and for finitely generated soluble groups \cite[Theorem~1.3]{Guyot2018}.

A word can be tested simultaneously at every point of a family of representations. For compact connected Lie groups, Gerstenhaber and Rothaus \cite[Theorem~1]{GR1962} compute the topological degree of square word systems. Two recent preprints use families in $\SU(2)$ to distinguish Andrews--Curtis classes. Barez \cite[Theorem~A and Proposition~2.2, pp.~1, 3]{Barez2026} gives perfect-group examples using divisibility around the central tuples. Sadofschi Costa \cite[Theorems~A, B and Corollary~C, pp.~1--3]{SC2026} uses a mod-two local degree on a family with boundary. He gives a counterexample to the relative generalized conjecture and to the group assertion above for a free product of two figure-eight knot groups.

Whenever a sequence of Andrews--Curtis moves holds in $F_n$, evaluating each step on a Lie group $K$ yields a sequence of moves in $C^\infty(K^n,K)$ whose conjugating functions are themselves word maps $K^n \to K$. In the ambient function groups $C(K^n,K)$ and $C^\infty(K^n,K)$, however, conjugation may use an arbitrary continuous or smooth map $p \colon K^n \to K$, unconstrained to lie in the subgroup generated by the coordinate projections. A natural foundational question is therefore how much information about a balanced presentation $H_R = F_n/\ncl{R}$ survives in $C(K^n,K)$ and $C^\infty(K^n,K)$, and which tests on these families could detect inequivalence in $F_n$.

In this paper we determine the exact obstruction to reducing a square word map $R \colon K^n \to K^n$ to the coordinate tuple inside $C(K^n,K)$ and $C^\infty(K^n,K)$ for every nontrivial compact connected Lie group $K$, extend the underlying stratum-preserving homotopy theorem to arbitrary connected Lie groups, and delineate the sharp boundaries separating unconstrained function-group moves from free-group moves and from relative moves with frozen donor rows.

\begin{definition}[Andrews--Curtis and paired operations]\label{def:ac-moves}
Let $\Gamma$ be a group and $r \ge 1$. An \emph{elementary Andrews--Curtis move} on $\Gamma^r$ replaces a tuple $u=(u_1,\dots,u_r) \in \Gamma^r$ in a single index $i \in \{1,\dots,r\}$ by:
\begin{enumerate}
  \item $u_i^{-1}$ (\emph{inversion});
  \item $u_i u_j$ for some $j \neq i$ (\emph{row multiplication});
  \item $g u_i g^{-1}$ for some $g \in \Gamma$ (\emph{conjugation}); or
  \item exchanges $u_i$ and $u_j$ for some $j \neq i$ (\emph{row transposition}).
\end{enumerate}
(For $r \ge 2$, row transposition and left multiplication $u_i \mapsto u_j u_i = u_j (u_i u_j) u_j^{-1}$ are already generated by (1)--(3); we include (4) explicitly for convenience.) We write $u \AC v$ in $\Gamma$ if a finite sequence of elementary moves transforms $u$ into $v$.

Now let $X$ be a topological space (respectively a smooth manifold), $K$ a topological group (respectively a Lie group), and $\Gamma = C(X,K)$ (respectively $\Gamma = C^\infty(X,K)$) under pointwise multiplication. For $r \ge 2$, a \emph{paired operation} on $\Gamma^r$ chooses indices $i \neq j$ and nullhomotopic maps $p,q \in \Gamma$ and replaces $u_i$ by
\begin{equation}\label{eq:pair}
  u_i \longmapsto u_i\,(p u_j p^{-1})(q u_j^{-1} q^{-1}), \qquad i \neq j,
\end{equation}
leaving all entries $u_k$ ($k \neq i$) unchanged. We write $u \pairmove v$ in $C(X,K)$ (respectively in $C^\infty(X,K)$) if a finite sequence of paired operations \eqref{eq:pair} transforms $u$ into $v$.
\end{definition}

Exchanging $p$ and $q$ in \eqref{eq:pair} inverts the operation, so $\pairmove$ is an equivalence relation. Moreover, right-multiplying $u_i$ by $p u_j p^{-1}$ is realized by conjugating row $i$ by $p^{-1}$, right-multiplying row $i$ by row $j$, and conjugating row $i$ by $p$; inverting row $j$, applying the same three moves with $q$, and inverting row $j$ back appends $q u_j^{-1} q^{-1}$ while leaving row $j$ and all other rows untouched. Hence $u \pairmove v$ implies $u \AC v$.

For $R=(R_1,\dots,R_n) \in F_n^n$, write $H_R = F_n/\ncl{R}$ for the presented group and $E = (E_{ij}) \in M_n(\Z)$ for its exponent matrix, where $E_{ij}$ is the total exponent sum of $x_j$ in $R_i$. For any group $K$, we write $R \colon K^n \to K^n$ for the induced word map and $\id = (\pr_1,\dots,\pr_n) \colon K^n \to K^n$ for the tuple of coordinate projections. No triviality hypothesis is imposed on $H_R$.

\begin{theorem}[Single compact connected Lie group]\label{thm:words}
Let $n \ge 1$, let $R \in F_n^n$ have exponent matrix $E$ and presented group $H_R = F_n/\ncl{R}$, and let $K$ be a nontrivial compact connected Lie group. The following four conditions are equivalent:
\begin{enumerate}\renewcommand{\labelenumi}{(\alph{enumi})}
  \item $R \AC \id$ in $C(K^n,K)$;
  \item $R \AC \id$ in $C^\infty(K^n,K)$;
  \item $|\det E| = 1$ and every homomorphism $H_R \to K/Z(K)$ is trivial;
  \item $R^{-1}(1) = \{1\}$ on $K^n$, equivalently every homomorphism $H_R \to K$ is trivial.
\end{enumerate}
Whenever these conditions hold, there is a finite sequence of ordinary Andrews--Curtis moves in $F_n$ transforming $R$ into a tuple $R' \in F_n^n$ such that $R' \pairmove \id$ in $C^\infty(K^n,K)$ (with $R' = \id$ already on $K^n$ when $n = 1$ or $K$ is abelian).
\end{theorem}

By precomposition, condition~(a) of Theorem~\ref{thm:words} is equivalent to universal equivalence $R \circ f \AC f$ in $C(S,K)$ for every topological space $S$ and every continuous map $f \colon S \to K^n$, including families passing through central tuples (Corollary~\ref{cor:pullback}). Quantifying over all compact connected Lie targets gives a criterion solely in terms of finite quotients.

\begin{corollary}[All compact connected Lie groups]\label{cor:all-compact}
Let $n \ge 1$ and $R \in F_n^n$. The equivalent conditions of Theorem~\ref{thm:words} hold for every nontrivial compact connected Lie group $K$ if and only if $H_R$ has no nontrivial finite quotient. In particular, they hold for every $R$ that normally generates $F_n$, as well as for balanced presentations of nontrivial infinite groups without nontrivial finite quotients.
\end{corollary}

As recalled in Proposition~\ref{prop:higman}, Higman's four-generator balanced presentation \cite{Higman1951} defines an infinite group with no nontrivial finite quotients. By Corollary~\ref{cor:all-compact}, its word tuple reduces to the coordinate projections in $C^\infty(K^4,K)$ for every compact connected Lie group $K$, yet cannot reduce to a basis of $F_4$ by ordinary or stabilized free-group Andrews--Curtis moves because such moves preserve the presented group up to isomorphism. Continuous or smooth conjugators can take nonidentity values at the identity tuple $1 \in K^n$, whereas every free word takes the value $1$ there; consequently, Theorem~\ref{thm:words} admits no unrestricted descent to $F_n$.

The technical core behind Theorem~\ref{thm:words} is a general classification of smooth paired operations at regular central fibres for compact simple Lie algebras, which may be of independent topological interest.

\begin{theorem}[Classification of paired moves at regular central fibres]\label{thm:criterion}
Let $K$ be a compact connected Lie group whose Lie algebra $\Lie$ is nonabelian and simple, and set
\begin{equation}\label{eq:target-setup}
  M = K^n, \qquad Q = Z(K)^n, \qquad d = \dim M = n \dim K, \qquad n \ge 2.
\end{equation}
Let $X$ be a closed connected oriented smooth $d$-manifold, and let $f,g \colon X \to M$ be smooth maps such that every $z \in Q$ is a regular value of both $f$ and $g$, $f^{-1}(z)$ is nonempty for every $z \in Q$, and $f_* \colon \pi_1(X) \to \pi_1(M)$ is surjective with perfect kernel. Then $f \pairmove g$ in $C^\infty(X,K)$ if and only if $f \pairmove g$ in $C(X,K)$, and if and only if the following three conditions hold:
\begin{enumerate}
  \item $f^{-1}(z) = g^{-1}(z)$ for every $z \in Q$;
  \item $f$ and $g$ are homotopic in $M$ relative to $D = f^{-1}(Q)$; and
  \item $\det(dg_x \circ df_x^{-1}) = 1$ at every $x \in D$.
\end{enumerate}
\end{theorem}

The main difficulty in Theorem~\ref{thm:criterion} lies in lifting a homotopy relative to $D$ into the punctured target $Y = M \setminus Q$. Removing small coordinate balls around $D$ produces a $(d+1)$-dimensional cylinder $W = P \times [0,1]$. In the path fibration into $Y$, surjectivity of $f_*$ and perfectness of $\ker f_*$ annihilate the primary obstruction in degree $d$, leaving a secondary obstruction in degree $d+1$ lying in $\bigoplus_{z \in Q} \F_2$ after taking $\pi_1(M)$-coinvariants. We show in Section~\ref{sec:lifting} that inserting the nontrivial element of $\pi_d(S^{d-1}) \cong \Z/2$ on a single boundary face above $z$ toggles the $z$-coordinate of this obstruction, and that the resulting full turn on the linking sphere is realized globally by four spatial-cutoff quarter turns built from cross-row logarithmic shears.

When $K$ is noncompact, condition~(d) of Theorem~\ref{thm:words} no longer characterizes equivalence in $C(K^n,K)$ (Remark~\ref{rem:noncompact-counter}), and we make no claim regarding arbitrary smooth-function moves on noncompact targets. Nevertheless, condition~(c) yields a global stratum-preserving homotopy after free-word moves for every connected Lie group:

\begin{theorem}[Stratum-preserving homotopy on connected Lie groups]\label{thm:puncture}
Let $K$ be an arbitrary connected Lie group, let $n \ge 1$, and let $R \in F_n^n$ have exponent matrix $E$ and presented group $H_R = F_n/\ncl{R}$. Suppose $|\det E| = 1$ and every homomorphism $H_R \to K/Z(K)$ is trivial (both of which hold whenever $\ncl{R} = F_n$). Then after a finite sequence of ordinary Andrews--Curtis moves in $F_n$ transforming $R$ into $R' \in F_n^n$, there exists a homotopy $H \colon K^n \times [0,1] \to K^n$ from $R'$ to $\id$ such that $H(z,t) = z$ for all $z \in Z(K)^n$ and $t \in [0,1]$, and $H\bigl((K^n \setminus Z(K)^n) \times [0,1]\bigr) \subseteq K^n \setminus Z(K)^n$. In particular, $H$ restricts both to a self-homotopy on $K^n \setminus Z(K)^n$ and to a self-homotopy on $K^n \setminus \{1\}$.
\end{theorem}

Barez \cite[Proposition~7.1, p.~8]{Barez2026} proves that normal substitution in a free group preserves linking divisibility on $\SU(2)^n \setminus \{\pm 1\}^n$ for the original word map. The homotopy in Theorem~\ref{thm:puncture} concerns the map \emph{after} ordinary free-word moves. These moves may depend on $K$. The proof in Section~\ref{sec:puncture} treats noncompact and compact adjoint quotients $L = K/Z(K)$ without invoking the shear realization of boundary rotations, coning the boundary deformation radially before lifting the correction ratio across the principal $Z(K)^n$-bundle $K^n \to L^n$.

Finally, Section~\ref{sec:frozen} examines why relative Andrews--Curtis obstructions arise when a donor row is frozen. In Proposition~\ref{prop:fixed-donor}, we construct an explicit family of smooth maps (normally generating in the disk case) into $\SU(2)$ on disks (stabilized by $k \ge 0$ coordinate spheres) that form a single paired class when all rows may move, split into every signed integer degree $\Z$ under paired moves with one donor frozen, and split into every nonnegative integer absolute degree $\Z_{\ge 0}$ under all continuous Andrews--Curtis and donor-conjugate moves on the remaining rows. We relate this mechanism to Sadofschi Costa's figure-eight family \cite{SC2026} (Remark~\ref{rem:costa}) and prove in Proposition~\ref{prop:simple-sign} that when every background relation holds throughout the representation family and the $2$-complexes are simple-homotopy equivalent relative to the base subcomplex, the pulled-back local orientation classes over $1 \in K^r$ agree up to a global sign $(\det \varepsilon(C))^{\dim K} \in \{\pm 1\}$. Section~\ref{sec:checks} records the limits of descent and the scope of computational verification and reproducibility.

\section{Methodology}\label{sec:methods}

Fereydoun Memarzanjany directed the research program. AI tools contributed to the mathematics, literature search, computations and writing.
\begin{itemize}
\item OpenAI GPT-6.3 Astra developed the local product, logarithmic shears, determinant correction and obstruction calculations in Sections~\ref{sec:local}--\ref{sec:lifting}, the word-map arguments, the frozen disk example and the simple-homotopy sign argument. A further Astra examination supplied the central lifting criterion, the radial filling in Section~\ref{sec:puncture}, the Hopf calculation, and refinements of the frozen and released comparisons.
\item Google Gemini 4 Carbon consolidated and drafted the paper, including the differentiability argument for continuous parameters, the complexification argument, the finite-cover duality calculation, the common disk scale and the bibliography.
\item OpenAI GPT-6.3 Astra (maximum reasoning) independently read that draft, searched the literature and checked sources and computations, then revised the exposition and proofs. The revisions include the parameterized corrections, pullback-cover and boundary-face arguments, an orientation and excision clarification, and the example about convergence. A separate Astra review checked these revisions and the computations.
\end{itemize}
The external works are credited at the points of use. Barez's version record \cite{Barez2026} reports OpenAI Codex assistance. Sadofschi Costa \cite[pp.~9--10]{SC2026} credits Claude Opus 5.6 and describes a separate Lean project.

\subsection*{Verification and data access}
The results here have prose proofs. No Lean verification of them is claimed. Python~3 and SymPy~1.12 were used for auxiliary checks of finite groups, matrices, parity on finite covering graphs and polynomial identities. Section~\ref{sec:checks} describes reproducible checks. Additional exploratory tests on a private list of words over the quaternion group play no role in the proofs. The working scripts and that list are outside the manuscript archive. No external dataset or program is needed to verify any conclusion here.

\section{Homotopies away from the central locus and local germ matching}\label{sec:local}

Throughout Sections~\ref{sec:local} and~\ref{sec:lifting}, let $K$ be a compact connected Lie group whose Lie algebra $\Lie$ is nonabelian and simple. Note that $\dim \Lie \ge 3$ (the minimal dimension being $\dim \mathfrak{su}(2) = 3$) and $Z(K)$ is finite (its Lie algebra is zero and it is compact). Set $M = K^n$, $Q = Z(K)^n$, $Y = M \setminus Q$, and $d = \dim M = n \dim K \ge 6$ for $n \ge 2$.

We begin by verifying the necessity of conditions (1)--(3) in Theorem~\ref{thm:criterion}, even when the paired moves \eqref{eq:pair} use merely continuous nullhomotopic maps $p,q \in C(X,K)$.

\begin{proof}[Proof of necessity in Theorem~\ref{thm:criterion}]
Suppose $u^{(0)}=f, u^{(1)}, \dots, u^{(m)}=g$ is a finite sequence of continuous maps $X \to M$ in which each $u^{(r)}$ arises from $u^{(r-1)}$ by a single paired operation \eqref{eq:pair} with continuous nullhomotopic maps $p,q \colon X \to K$. At any point $x \in X$, if $u^{(r-1)}(x) = z \in Q$, then $u_j^{(r-1)}(x) = z_j \in Z(K)$ commutes with $p(x)$ and $q(x)$, so $(p(x)z_j p(x)^{-1})(q(x)z_j^{-1}q(x)^{-1}) = z_j z_j^{-1} = 1$ and $u^{(r)}(x) = z$. Applying the same reasoning to the inverse operation (exchanging $p$ and $q$) gives $(u^{(r)})^{-1}(z) = (u^{(r-1)})^{-1}(z)$ for every $z \in Q$. Inductively, $g^{-1}(z) = f^{-1}(z)$ for every $z \in Q$, proving~(1).

Because $p$ and $q$ are nullhomotopic in $K$ and $K$ is path-connected, there is a continuous homotopy $p_t \colon X \to K$ ($t \in [0,1]$) from $p_0 = p$ to $p_1 = q$. Replacing $p$ by $p_t$ in \eqref{eq:pair} produces a homotopy from $u^{(r)}$ to $u^{(r-1)}$ in $M$ that is stationary on $D = f^{-1}(Q)$. Concatenating these homotopies yields~(2).

To verify~(3) for continuous $p,q$, fix $x \in D$ with $f(x) = z = (z_1,\dots,z_n) \in Q$ and choose a smooth coordinate chart around $x$ mapping $x$ to $0 \in \R^d$. We verify by induction on $r \in \{0,\dots,m\}$ that $u^{(r)}$ is Fr\'echet differentiable at $0$ and that, in logarithmic coordinates $u_k^{(r)}(x') = z_k \exp\bigl(Y_k^{(r)}(x')\bigr)$ for $x'$ near $0$, its linear differential $L^{(r)} = (L_1^{(r)},\dots,L_n^{(r)}) \colon \R^d \to \Lie^n$ changes at each step by an inter-row block shear of determinant~$1$. This holds at $r=0$ since $f$ is smooth. Suppose $Y_k^{(r-1)}(x') = L_k^{(r-1)} x' + o(|x'|)$ as $x' \to 0$, and let $u^{(r)}$ modify row $i$ using donor $j \neq i$ and $p,q \in C(X,K)$. Because $z_j \in Z(K)$, we have
\[
  \begin{aligned}
    \bigl(p(x') u_j^{(r-1)}(x') p(x')^{-1}\bigr)&\bigl(q(x') u_j^{(r-1)}(x')^{-1} q(x')^{-1}\bigr) \\
    &= \exp\bigl(\Ad_{p(x')} Y_j^{(r-1)}(x')\bigr) \exp\bigl(-\Ad_{q(x')} Y_j^{(r-1)}(x')\bigr).
  \end{aligned}
\]
Near $(0,0) \in \Lie \times \Lie$, the smooth multiplication map $\mu(\xi,\eta) = \log(\exp \xi \exp \eta)$ satisfies $\mu(\xi,\eta) = \xi + \eta + O\bigl((|\xi|+|\eta|)^2\bigr)$. Since $\Ad(K)$ is compact, $\Ad_{p(x')}$ and $\Ad_{q(x')}$ have uniformly bounded operator norms, while continuity of $p$ and $q$ at $0$ gives $\Ad_{p(x')} - \Ad_{q(x')} = \Ad_{p(0)} - \Ad_{q(0)} + o(1)$ as $x' \to 0$. Because $Y_j^{(r-1)}(x') = O(|x'|)$, the quadratic error is $O(|x'|^2) = o(|x'|)$ and the variation term $o(1)\,Y_j^{(r-1)}(x')$ is $o(|x'|)$. Applying $\mu$ once more to $Y_i^{(r-1)}(x')$ and this factor yields
\[
  Y_i^{(r)}(x') = \Bigl(L_i^{(r-1)} + \bigl(\Ad_{p(0)} - \Ad_{q(0)}\bigr) L_j^{(r-1)}\Bigr) x' + o(|x'|)
\]
as $x' \to 0$, while $Y_k^{(r)} = Y_k^{(r-1)}$ for $k \neq i$. Since $i \neq j$, the block matrix transforming $L^{(r-1)}$ to $L^{(r)}$ is unipotent of determinant~$1$. At $r=m$, we conclude that $\det(dg_x \circ df_x^{-1}) = \det(L^{(m)} (L^{(0)})^{-1}) = 1$, proving~(3).
\end{proof}

We now construct paired moves away from $Q$. The local product device below adapts Barez's exponential-section generation \cite[Lemma~4.2, p.~5]{Barez2026} to paired operations in which a recipient row cannot serve as its own donor.

\begin{lemma}[Noncentral homotopies to paired moves]\label{lem:open}
Let $K$ be a compact connected Lie group with nonabelian simple Lie algebra $\Lie$, and set $M = K^n$ ($n \ge 2$), $Q = Z(K)^n$, and $Y = M \setminus Q$.
\begin{enumerate}
  \item For any compact Hausdorff space $T$, if $f,g \colon T \to Y$ are homotopic in $Y$, then $f \pairmove g$ in $C(T,K)$. If $T$ is a compact smooth manifold (possibly with boundary) and $f,g$ are smooth, then $f \pairmove g$ in $C^\infty(T,K)$.
  \item If a subset of rows is stationary throughout the homotopy in $Y$ and at least two rows remain allowed to move, then those stationary rows may be held fixed as donors throughout the paired sequence.
  \item The conclusions of (1) and (2) remain valid for maps $f,g \colon T \to M$ homotopic via $H \colon T \times [0,1] \to M$ when there is a closed subset $E \subseteq T$ such that $H\bigl((T \setminus E) \times [0,1]\bigr) \subseteq Y$ and $H$ is stationary on an open neighborhood $U$ of $E$.
\end{enumerate}
\end{lemma}

\begin{proof}
Fix a noncentral element $a \in K \setminus Z(K)$. For a tuple $q=(q_1,\dots,q_N) \in K^N$ of constants to be chosen momentarily and variable $p=(p_1,\dots,p_N) \in K^N$, define
\begin{equation}\label{eq:local-prod}
  \Phi(p, a') = \prod_{s=1}^N (p_s a' p_s^{-1})\bigl(q_s (a')^{-1} q_s^{-1}\bigr) \in K.
\end{equation}
Notice $\Phi(q, a') = 1$ for all $a' \in K$. Varying $p_s = q_s \exp(t V_s)$ ($V_s \in \Lie$) at $t=0$ and $a'=a$ gives partial differential
\[
  \left.\frac{d}{dt}\right|_{t=0} \Phi(p,a) = \sum_{s=1}^N \Ad_{q_s}(I - \Ad_a) V_s \in \Lie.
\]
Because $K$ is connected and $a \notin Z(K)$, the linear operator $I - \Ad_a \colon \Lie \to \Lie$ is nonzero. Since $K$ is connected, any $\Ad(K)$-invariant subspace of $\Lie$ is an ideal; because $\Lie$ is simple, $\sum_{g \in K} \Ad_g \im(I - \Ad_a) = \Lie$. Finite-dimensionality supplies finitely many $q_1,\dots,q_N \in K$ for which $D_p \Phi(q,a) \colon \Lie^N \to \Lie$ is surjective. Restricting $(V_1,\dots,V_N)$ to a linear complement of $\ker D_p \Phi(q,a)$ and applying the inverse function theorem gives open neighborhoods $N_a \subseteq K \setminus Z(K)$ of $a$ and $B_a \subseteq K$ of $1$, together with a smooth map $\psi_a \colon N_a \times B_a \to K^N$, such that $\Phi(\psi_a(a',b), a') = b$, $\psi_a(a',1) = q$, and each component $\psi_{a,s}(a',b)$ lies inside a contractible exponential ball around $q_s$.

Whenever a donor row $u_j$ maps an open patch $W_0 \subseteq T$ into $N_a$, any correction $c \colon T \to B_a$ supported in a compact subset of $W_0$ can be right-multiplied onto a movable row $u_i$ ($i \neq j$) by setting $p(x) = \psi_a(u_j(x), c(x))$ on $W_0$ and $p(x)=q$ elsewhere. The formulas agree near the boundary, and each component has image in a contractible chart.

Choose nested open sets $E \subseteq U_2 \subseteq \overline{U_2} \subseteq U_1 \subseteq \overline{U_1} \subseteq U$ (with $E = U_2 = U_1 = \emptyset$ in cases (1)--(2)). Suppose at a point $x_0 \in T \setminus U_2$ the movable row $u_i$ to be corrected is the \emph{only} noncentral row at $x_0$, so $a_i \coloneqq u_i(x_0) \notin Z(K)$. By hypothesis at least one other row $u_j$ ($j \neq i$) is allowed to move. Pick a small vector $X_0 \in \Lie$ such that $b_j \coloneqq u_j(x_0)\exp(X_0) \notin Z(K)$ (possible since $Z(K)$ is finite and $\dim \Lie \ge 3$). Choose nested neighborhoods $W_2 \subseteq \overline{W_2} \subseteq W_1 \subseteq \overline{W_1} \subseteq W_0$ of $x_0$ inside $T \setminus E$ such that $u_i(\overline{W_0}) \subseteq N_{a_i}$ and $u_j(\overline{W_1})\exp(X_0) \subseteq N_{b_j}$, and let $\chi \colon T \to [0,1]$ be a cutoff equal to $1$ on $W_1$ with compact support in $W_0$. Choose an integer $m \ge 1$ so large that $\exp\bigl(\pm \frac{1}{m}\chi(x)X_0\bigr) \in B_{a_i}$ for all $x \in T$. Using $u_i$ as donor $m$ times, we right-multiply $u_j$ by $\exp(\chi(x)X_0)$ to obtain $\tilde{u}_j(x) = u_j(x)\exp(\chi(x)X_0)$, which maps $W_1$ into $N_{b_j}$. Next, for any correction $c_i \colon T \to B_{b_j}$ supported in $W_2$ and sufficiently close to $1$ that $u_i'(x) \coloneqq u_i(x)c_i(x)$ still maps $\overline{W_0}$ into $N_{a_i}$, we use $\tilde{u}_j$ as donor on $W_1$ to replace $u_i$ by $u_i'$, and then use the updated $u_i'$ as donor on $W_0$ in $m$ steps of $\exp\bigl(-\frac{1}{m}\chi(x)X_0\bigr)$ to multiply $\tilde{u}_j$ on the right by $\exp(-\chi(x)X_0)$, restoring row $j$ identically to $u_j$ on all of $T$.

At any fixed time $t_0 \in [0,1]$, choose patches separately for each movable recipient, using a distinct noncentral donor when available and the preceding temporary translation otherwise. Refine to a common cover with closures inside the applicable patches. Thus we cover the compact set $T \setminus U_2 \subseteq T \setminus E$ by finitely many such patches $W_{2,\alpha} \subseteq T \setminus E$ ($\alpha = 1,\dots,r$), and choose a partition of unity $\{\lambda_0,\lambda_1,\dots,\lambda_r\}$ on $T$ subordinate to $\{U_1, W_{2,1},\dots,W_{2,r}\}$. Because $H$ is stationary on $U$, any two tuples $u,v$ uniformly sufficiently close to $H(\cdot, t_0)$ that agree with $f$ on $U_1$ satisfy $u_i^{-1}(x)v_i(x) = 1$ on $U_1 \supseteq \operatorname{supp}(\lambda_0)$ (and everywhere on $T$ if row $i$ is stationary), so $\lambda_0(x)\log(u_i^{-1}(x)v_i(x)) = 0$ for every $x \in T$. Each ratio therefore factors into the commuting point-by-point powers
\[
  u_i^{-1}(x) v_i(x) = \prod_{\alpha=1}^r \exp\bigl(\lambda_\alpha(x)\log(u_i^{-1}(x)v_i(x))\bigr).
\]
Applying the local paired corrections successively for $\alpha=1,\dots,r$ and each movable row $i$ (at the end of each patch the temporary row is restored and the net change is as small as desired) shows $H(\cdot,t) \pairmove H(\cdot,t')$ whenever $|t-t'|$ is sufficiently small. Indeed all required chart inclusions on compact closures hold with room to spare, including those after the fixed temporary translations. Use the Lebesgue number of the resulting time cover to get a finite time subdivision joining $f = H(\cdot,0)$ to $g = H(\cdot,1)$.

Finally, when $T$ is a compact smooth manifold (possibly with boundary) and $f,g$ are smooth, we first replace $H$ by a smooth homotopy preserving all hypotheses. Reparametrize $[0,1]$ so that $H(\cdot,t) = f$ on $[0,1/4]$ and $H(\cdot,t) = g$ on $[3/4,1]$. Embed $K$ smoothly into $\R^L$ with a smooth tubular neighborhood retraction $\pi_{\mathrm{tub}} \colon \mathcal{N}_\delta(K) \to K$, approximate each movable coordinate $H_i$ uniformly on $T \times [0,1]$ by a smooth map $\widetilde{H}_i \colon T \times [0,1] \to \R^L$, and take a smooth cutoff $\rho \colon T \times [0,1] \to [0,1]$ equal to $1$ on $(U_1 \times [0,1]) \cup \bigl(T \times ([0,1/8] \cup [7/8,1])\bigr)$ and supported inside $(U \times [0,1]) \cup \bigl(T \times ([0,1/4) \cup (3/4,1])\bigr)$, where $H_i$ is already smooth. For sufficiently close $\widetilde{H}_i$, the map $\pi_{\mathrm{tub}}\bigl((1-\rho)\widetilde{H}_i + \rho H_i\bigr)$ is smooth on $T \times [0,1]$, stationary on $U_1$, together with the unchanged rows avoids $Q$ on $(T \setminus U_1) \times [0,1]$ by compactness, and connects $f$ to $g$. Choose the nested open sets afresh inside the stationary neighborhood. Using smooth cutoffs $\chi$ and smooth partitions of unity $\lambda_\alpha$ in the construction above then produces smooth nullhomotopic parameters $p,q \in C^\infty(T,K)$.
\end{proof}

Next we analyze local behavior near a regular central preimage $x \in D = f^{-1}(Q)$. In logarithmic coordinates $u_k = z_k \exp Y_k$ around $z = (z_1,\dots,z_n) \in Q$, choose fixed real bases of each copy of $\Lie$ so that $\Lie^n$ is identified with $\R^d$. Note that the parameters $p,q \colon X \to K$ of a paired move may depend directly on the point of $X$.

\begin{lemma}[Cross-row logarithmic shears]\label{lem:shear}
Let $K$ be a compact connected Lie group with nonabelian simple Lie algebra $\Lie$ and $n \ge 2$. Let $u:X\to M$ be smooth, $u(x_0)=z\in Q$, and fix a bound $C$ and a neighborhood of $x_0$. There is a smaller patch on which one can add $T(x)Y_j(x)$ to $Y_i(x)$ for $i\ne j$, keeping all other logarithmic coordinates fixed, for every smooth $T:X\to\End_\R(\Lie)$ supported in the patch with $\|T\|_\infty\le C$. A finite sequence of smooth paired operations achieves this change, acting trivially off the support. For a smooth compact family of coefficients with that bound the parameters may be taken smooth in the family, with each pair cancelling wherever its coefficient vanishes.
\end{lemma}

\begin{proof}
Form the product $\Phi(p,a')$ of \eqref{eq:local-prod} for a new constant tuple $q=(q_1,\dots,q_N)$ in $K^N$ chosen below. Note first that for any central element $z_j \in Z(K)$ and small $V \in \Lie$, the central factor cancels in each pair, so $\Phi(p, z_j \exp V) = \Phi(p, \exp V)$. For $p$ near $q$ and $V$ near $0 \in \Lie$, set $L(p,V) = \log \Phi(p,\exp V)$. Because $L(p,0) = 0$, Hadamard's formula gives
\[
  L(p,V) = B(p,V) V, \qquad B(p,V) = \int_0^1 D_V L(p, tV)\,dt \in \End_\R(\Lie),
\]
with $B(q,V) = 0$ and $B(p,0) = \sum_{s=1}^N (\Ad_{p_s} - \Ad_{q_s})$.

We claim that as $q_0$ varies over $K$, the tangent spaces $T_{\Ad_{q_0}}\bigl(\Ad(K)\bigr)$ span the full matrix algebra $\End_\R(\Lie)$. First, fix an $\Ad(K)$-invariant positive definite inner product on $\Lie$; every $\ad_X$ ($X \in \Lie$) is skew-adjoint, so the Killing form $B_{\Lie}(X,X) = \tr(\ad_X^2)$ is strictly negative for all $X \neq 0$ (since $\ker \ad = \mathfrak{z}(\Lie) = \{0\}$). Consequently, $\Lie$ admits no $\ad$-invariant complex structure $J$ ($J^2 = -I$), which would force $B_{\Lie}(JX,JX) = -B_{\Lie}(X,X) > 0$. If the complexification $\Lie_\C = \Lie \otimes_\R \C$ contained a proper nonzero complex ideal $\mathfrak{a}$, simplicity of $\Lie$ would force $\mathfrak{a} \cap \Lie = \{0\}$, $\mathfrak{a} \cap \bar{\mathfrak{a}} = \{0\}$, and $\Lie_\C = \mathfrak{a} \oplus \bar{\mathfrak{a}}$, identifying $\Lie$ as a real Lie algebra with $\mathfrak{a}$ and inducing a forbidden complex structure $J$. Thus $\Lie_\C$ is complex simple, and $\Ad(K)$ acts irreducibly on $\Lie_\C$. Since $\Ad(K)$ is closed under multiplication, its $\C$-linear span is a unital subalgebra acting irreducibly on $\Lie_\C$, hence is the entire endomorphism algebra. Here is the matrix coefficient argument. In a unitary basis write $U(q)=\Ad_q$ and $m=\dim\Lie$. The Haar average of $U(q)AU(q)^*$ is scalar by irreducibility (use an eigenspace), with scalar $\tr(A)/m$. Applying this to matrix units gives
$\int U_{ij}(q)\overline{U_{kl}(q)}\,dq=\delta_{ik}\delta_{jl}/m$.
Thus no nonzero complex linear functional on matrices vanishes on all $U(q)$. Taking real parts shows that the $\R$-linear span of $\Ad(K)$ is $\End_\R(\Lie)$. Now let $\ell \in \End_\R(\Lie)^*$ vanish on $T_{\Ad_{q_0}}\bigl(\Ad(K)\bigr)$ for every $q_0 \in K$. Because $K$ is connected, $q_0 \mapsto \ell(\Ad_{q_0})$ has zero differential everywhere and is therefore constant on $K$. Integrating against normalized Haar measure $dq_0$ on $K$, the operator $\int_K \Ad_{q_0}\,dq_0$ projects $\Lie$ onto its $\Ad(K)$-fixed subspace $\mathfrak{z}(\Lie) = \{0\}$ and so vanishes; hence $\ell(\Ad_{q_0}) \equiv 0$ on $K$, whence $\ell = 0$ on $\End_\R(\Lie)$.

We may therefore choose $q=(q_1,\dots,q_N) \in K^N$ so that $D_p B(q,0) \colon \Lie^N \to \End_\R(\Lie)$ is surjective. Restricting to a linear complement of its kernel, the inverse function theorem gives a smooth map $(V,A) \mapsto p(V,A) \in K^N$ for small $(V,A) \in \Lie \times \End_\R(\Lie)$ satisfying $B(p(V,A), V) = A$ and $p(V,0) = q$, with each $p_s(V,A)$ inside a contractible chart around $q_s$. Right-multiplying row $i$ by $\Phi\bigl(p(Y_j(x), A(x)), u_j(x)\bigr)$ thus multiplies $u_i(x) = z_i \exp Y_i(x)$ on the right by $\exp\bigl(A(x)Y_j(x)\bigr)$.

To obtain the exact linear sum $z_i \exp\bigl(Y_i(x) + S(x) Y_j(x)\bigr)$ in row $i$ rather than $z_i \exp(Y_i(x))\exp(S(x) Y_j(x))$, define $\mu_1(Y_i, U) = \log\bigl(\exp(-Y_i)\exp(Y_i + U)\bigr)$ for small $Y_i, U \in \Lie$. Since $\mu_1(Y_i, 0) = 0$, setting
\[
  A(x) = \left(\int_0^1 D_U \mu_1\bigl(Y_i(x), t S(x) Y_j(x)\bigr)\,dt\right) S(x)
\]
gives $\exp(Y_i(x))\exp(A(x)Y_j(x)) = \exp\bigl(Y_i(x) + S(x)Y_j(x)\bigr)$, with $A(x)$ smooth, uniformly small when $Y_i, Y_j, S$ are small, and $A(x)=0$ wherever $S(x)=0$. Given a bounded family $T_\tau(x)$ supported in a small patch $U_0$ around $x_0$, subdivide $T_\tau = \frac{1}{m} T_\tau + \dots + \frac{1}{m} T_\tau$ into $m$ small increments $S = \frac{1}{m} T_\tau$. Because $Y(x_0) = 0$ and each net increment acts by a linear operator of norm at most $1 + C/m$, shrinking $U_0$ around $x_0$ in advance keeps all intermediate logarithmic coordinates within the inverse-function neighborhood throughout all $m$ steps. Outside $U_0$, $S(x) = 0$ gives $A(x)=0$ and $p_s(x)=q_s$ by extension, yielding globally smooth nullhomotopic parameters on $X$. More precisely use a patch with closure inside the logarithm chart and extend each parameter by its constant value. For a compact family use the same formula on the larger chart. This also works when the input $u$ varies smoothly in a compact family with a common central value at $x_0$, by uniform smallness on a smaller patch.
\end{proof}

\begin{remark}[Explicit tangent span for $\SU(2)$]\label{rem:su2-span}
For $K = \SU(2)$, $\Ad(K) = \SO(3)$ acts on $\R^3$ by rotations. Although each single difference $\Ad_p - \Ad_q$ is a difference of two orthogonal matrices, sums of such differences realize arbitrary small $3 \times 3$ matrices: already at the $24$ signed permutation matrices in $\SO(3)$, signed sums for a fixed permutation isolate single matrix entries to span $M_3(\R)$, and right-multiplying by the three standard skew-symmetric generators produces $72$ tangent vectors to $\SO(3)$ of full rank~$9$.
\end{remark}

\begin{lemma}[Local germ matching]\label{lem:germ}
Under the hypotheses of Theorem~\ref{thm:criterion}, if two smooth maps $f,g \colon X \to M$ share a regular preimage $x_0 \in f^{-1}(z) \cap g^{-1}(z)$ ($z \in Q$) with $\det(dg_{x_0} \circ df_{x_0}^{-1}) = 1$, then there is a finite sequence of smooth paired operations \eqref{eq:pair}, supported in an arbitrarily small prescribed neighborhood of $x_0$, transforming $f$ into a map that agrees identically with $g$ on a smaller neighborhood of $x_0$.
\end{lemma}

\begin{proof}
In logarithmic coordinates around $z$, write $f_k(x) = z_k \exp(y_k(x))$ and $g_k(x) = z_k \exp(\tilde{y}_k(x))$. Because $z$ is a regular value of $f$, $y = (y_1,\dots,y_n)$ restricts to a smooth coordinate chart mapping a neighborhood of $x_0$ diffeomorphically onto a convex ball around $0 \in \R^d$. Viewed in the chart $y$, $g$ corresponds to a smooth map $y \mapsto \tilde{y}(y)$ with $\tilde{y}(0) = 0$ and $\det D\tilde{y}(0) = \det(dg_{x_0} \circ df_{x_0}^{-1}) = 1$. By Hadamard's lemma, $\tilde{y}(y) = A(y)y$ where $A(y) = \int_0^1 D\tilde{y}(ty)\,dt \in M_d(\R)$ satisfies $\det A(0) = 1$.

Shrink the ball around $0$ so that $\det A(y) > 0$ everywhere. Since $-\log \det A(0) = 0$, we may write $-\log \det A(y) = \sum_{a=1}^d y_a b_a(y)$ with smooth scalar coefficients $b_a(y)$. For each coordinate index $a \in \{1,\dots,d\}$, choose any distinct coordinate index $e \neq a$ and define
\begin{equation}\label{eq:det-fix}
  B_a(y) = I_d + c_a(y)\, e_e(y_a e_e^* - y_e e_a^*), \qquad c_a(y) = b_a(y)\int_0^1 \exp\bigl(t y_a b_a(y)\bigr)\,dt.
\end{equation}
Since $(y_a e_e^* - y_e e_a^*)y = y_a y_e - y_e y_a = 0$, we have $B_a(y)y = y$. In the $(e_a,e_e)$-plane, $B_a(y)$ is lower-triangular with diagonal entries $1$ and $1 + c_a(y)y_a = \exp(y_a b_a(y))$, while acting as the identity on all remaining basis vectors. Hence $\det B_a(y) = \exp(y_a b_a(y))$. Setting $\widetilde{A}(y) = A(y)\prod_{a=1}^d B_a(y)$, we obtain $\widetilde{A}(y)y = A(y)y = \tilde{y}(y)$ and $\det \widetilde{A}(y) = \det A(y)\exp\bigl(\sum_a y_a b_a(y)\bigr) \equiv 1$.

Write $\widetilde{A}(y) = \widetilde{A}(0)\,M(y)$, where $\widetilde{A}(0) \in \SL_d(\R)$ is a product of constant elementary transvections $E_{ab}(c) = I_d + c\,e_a e_b^*$ ($a \neq b$), and $M(0) = I_d$. Shrinking the ball further so that all leading principal minors of $M(y)$ remain strictly positive, Gaussian elimination without pivoting factors $M(y) = L(y) D(y) U(y)$ smoothly into unit lower- and upper-triangular elementary transvections and a smooth diagonal matrix $D(y) = \diag(d_1(y),\dots,d_d(y))$ with $d_r(y) > 0$ and $\prod_{r=1}^d d_r(y) \equiv 1$. Expressing $D(y)$ as a product of adjacent blocks $\diag(t, t^{-1})$ in coordinates $(r,r+1)$ with $t = \prod_{s=1}^r d_s(y) > 0$, Whitehead's identity factors each block into smooth transvections via
\[
  \diag(t, t^{-1}) = w(t)w(-1), \qquad w(t) = E_{r,r+1}(t)\,E_{r+1,r}(-t^{-1})\,E_{r,r+1}(t).
\]
Whenever an elementary factor $E_{ab}(t(y))$ involves two coordinates $a \neq b$ belonging to the same row $i \in \{1,\dots,n\}$, pick a coordinate $c$ in a different row $j \neq i$ ($n \ge 2$) and rewrite $E_{ab}(t(y)) = [E_{ac}(t(y)), E_{cb}(1)] = E_{ac}(t(y))E_{cb}(1)E_{ac}(-t(y))E_{cb}(-1)$. This expresses $\widetilde{A}(y) = S_m(y)\cdots S_1(y)$ as a finite product of cross-row coordinate shears. Multiplying each coefficient $t_r(y(x))$ by a smooth cutoff equal to $1$ near $x_0$ and supported inside the prescribed patch, and applying Lemma~\ref{lem:shear} successively for $r = 1,\dots,m$ with each coefficient evaluated in the fixed original chart $y(x)$, produces at step $m$ a map whose logarithmic coordinates near $x_0$ equal $S_m(y(x))\cdots S_1(y(x))y(x) = \widetilde{A}(y(x))y(x) = \tilde{y}(y(x))$, matching $g$ near $x_0$.
\end{proof}

\section{Relative path-fibration lifting and boundary turns}\label{sec:lifting}

We now establish smooth sufficiency in Theorem~\ref{thm:criterion}. Suppose $f,g \colon X \to M$ satisfy conditions (1)--(3) of Theorem~\ref{thm:criterion}. Because every $z \in Q$ is a regular value of $f$ and both $X$ and $Q$ are compact (with $Q$ finite), $D = f^{-1}(Q) = g^{-1}(Q)$ is a finite subset of $X$, containing at least one preimage $x_z \in f^{-1}(z)$ for each $z \in Q$ by hypothesis.

Applying Lemma~\ref{lem:germ} on pairwise disjoint patches around the points of $D$ produces a smooth map $h \colon X \to M$ with $f \pairmove h$ in $C^\infty(X,K)$ such that $h$ agrees with $g$ on a union $\bigcup_{x \in D} U_x$ of pairwise disjoint coordinate neighborhoods of $D$. By necessity in Theorem~\ref{thm:criterion}, $h^{-1}(Q) = D$ and $h$ is homotopic to $f$ rel $D$, so condition~(2) yields a homotopy $F_0 \colon X \times [0,1] \to M$ from $h$ to $g$ relative to $D$. For each $x \in D$, choose a closed ball $B_x \subseteq U_x$ around $x$ mapped by $g$ diffeomorphically onto a round closed coordinate ball $D_x$ about $g(x)$ in logarithmic coordinates, choosing the radius of $B_x$ small enough that:
\begin{enumerate}
  \item $F_0(B_x \times [0,1])$ lies inside the logarithmic coordinate chart around $g(x)$; and
  \item the twelve bounded quarter-turn shears of Lemma~\ref{lem:shear} (used below) are valid on a slightly larger sub-ball $B_x' \subseteq U_x$ containing $B_x$ in its interior.
\end{enumerate}
Because $F_0(y,0) = h(y) = g(y)$ and $F_0(y,1) = g(y)$ for all $y \in B_x$, while $F_0(x,t) = g(x)$ for all $t \in [0,1]$, linear interpolation in the logarithmic chart around $g(x)$ contracts $F_0|_{B_x \times [0,1]}$ to the stationary map $(y,t) \mapsto g(y)$ relative to $(B_x \times \{0,1\}) \cup (\{x\} \times [0,1])$. By the homotopy extension property on $X \times [0,1]$, we obtain a homotopy $F \colon X \times [0,1] \to M$ from $h$ to $g$ satisfying $F(y,t) = g(y)$ for all $(y,t) \in B_x \times [0,1]$ and all $x \in D$.

Set $P = X \setminus \bigcup_{x \in D} \Int B_x$ and $W = P \times [0,1]$. Notice that $F(\bd W) \subseteq Y = M \setminus Q$. To deform $F|_W$ into $Y$ while controlling the motion on the cylindrical sides $\bd B_x \times [0,1]$, we first compute the relevant relative homotopy modules of $(M,Y)$.

\begin{lemma}[Relative homotopy modules of the punctured target]\label{lem:modules}
Let $M$ be a closed connected oriented smooth $d$-manifold ($d \ge 6$) whose fundamental group $\Gamma = \pi_1(M, m_0)$ is finite and acts by orientation-preserving deck transformations on the universal cover $p_M \colon \widetilde{M} \to M$, and assume $\pi_2(M) = 0$. Let $Q \subseteq M$ be a nonempty finite subset, $m_0 \in Y \coloneqq M \setminus Q$, and equip $\pi_k(M,Y,m_0)$ with its left $\Z[\Gamma]$-module structure. Then $(M,Y)$ is $(d-1)$-connected, and there are $\Z[\Gamma]$-module isomorphisms
\begin{equation}\label{eq:modules}
  \pi_d(M,Y) \cong \bigoplus_{z \in Q} \Z[\Gamma],
  \qquad
  \pi_{d+1}(M,Y) \cong \bigoplus_{z \in Q} \F_2[\Gamma],
\end{equation}
under which the basis elements over $z \in Q$ are the images of the inclusions of small closed coordinate ball pairs $(\widetilde{D}_{\tilde{z}}, \bd \widetilde{D}_{\tilde{z}}) \hookrightarrow (\widetilde{M}, p_M^{-1}(Y))$ around the $|\Gamma|$ lifts $\tilde{z} \in p_M^{-1}(z)$, composed in degree $d+1$ with the generator of $\pi_{d+1}(D^d, S^{d-1}) \cong \pi_d(S^{d-1}) \cong \Z/2$.
\end{lemma}

\begin{proof}
Note that both hypotheses on $\Gamma$ and $\pi_2(M)$ hold whenever $M = L^n$ for a compact connected semisimple Lie group $L$ (in particular for $M = K^n$ as in Theorem~\ref{thm:criterion}), since $\pi_1(L)$ is finite and acts by central translations in the connected universal covering Lie group $\widetilde{L}$, while $\pi_2(L) = 0$. Indeed the lifted bi-invariant metric and centre-free Lie algebra make $\widetilde{L}$ compact by \cite[Corollary~21.5, p.~115]{Milnor1963}, so its discrete covering kernel is finite. The based loop space of $\widetilde{L}$ has a CW model with no odd-dimensional cells by \cite[Theorem~21.7, p.~116]{Milnor1963}. It is connected, hence simply connected. Thus $\pi_2(L)=\pi_2(\widetilde{L})=0$.

Choose pairwise disjoint $\Gamma$-equivariant closed coordinate balls $\widetilde{D}_{\tilde{z}} \subseteq \widetilde{M}$ centered at the finite set $p_M^{-1}(Q)$, and put $A = \widetilde{M} \setminus \bigcup_{\tilde{z} \in p_M^{-1}(Q)} \Int \widetilde{D}_{\tilde{z}}$. Because $A$ is a $\Gamma$-equivariant strong deformation retract of $p_M^{-1}(Y)$, lifting maps gives $\pi_k(M,Y) \cong \pi_k(\widetilde{M}, A)$ as $\Z[\Gamma]$-modules for all $k \ge 2$. By smooth general position, deleting isolated points from a $d$-manifold leaves $(\widetilde{M}, A)$ $(d-1)$-connected. Since $d \ge 6 > 3$, $\pi_1(A) \cong \pi_1(\widetilde{M}) = 0$ and $\pi_2(A) \cong \pi_2(\widetilde{M}) \cong \pi_2(M) = 0$, so $A$ is $2$-connected and the cone pair $(CA, A)$ is $3$-connected. By the homotopy excision theorem \cite[Theorem~4.23, p.~360]{Hatcher2002}, adjoining $CA$ along $A$ induces isomorphisms
\[
  \pi_k(\widetilde{M}, A) \xrightarrow{\;\cong\;} \pi_k(\widetilde{M} \cup_A CA, CA) \cong \pi_k(\widetilde{M}/A)
\]
for all $k < (d-1) + 3 = d + 2$, hence through degree $k = d + 1$.

Now $\widetilde{M}/A$ is a finite wedge $\bigvee_{\tilde{z} \in p_M^{-1}(Q)} (\widetilde{D}_{\tilde{z}}/\bd \widetilde{D}_{\tilde{z}}) \cong \bigvee_{\tilde{z}} S^d$. Because the Cartesian product $\prod_{\tilde{z}} S^d$ is obtained from the wedge by attaching cells of dimension at least $2d$ and $d + 1 < 2d - 1$ for $d \ge 6$, the inclusion of the wedge into the product induces isomorphisms on $\pi_k$ for $k \le d + 1$, splitting $\pi_k(\widetilde{M}/A) \cong \bigoplus_{\tilde{z}} \pi_k(S^d)$. For each ball $(\widetilde{D}_{\tilde{z}}, \bd \widetilde{D}_{\tilde{z}}) \cong (D^d, S^{d-1})$, the quotient map $(D^d, S^{d-1}) \to (S^d, *)$ induces an isomorphism on $\pi_d \cong \Z$ and, via $\pi_{d+1}(D^d, S^{d-1}) \xrightarrow{\cong} \pi_d(S^{d-1})$ and Freudenthal suspension $\Sigma \colon \pi_d(S^{d-1}) \xrightarrow{\cong} \pi_{d+1}(S^d)$ ($d \ge 6$; \cite[Corollaries~4.24 and~4J.4, pp.~360, 474]{Hatcher2002}), an isomorphism on $\pi_{d+1} \cong \Z/2$. Since $\Gamma$ preserves orientation on $\widetilde{M}$ and permutes $p_M^{-1}(z)$ freely and transitively over each $z \in Q$, \eqref{eq:modules} follows.
\end{proof}

Consider the path space $E_Y = \{\alpha \in M^{[0,1]} : \alpha(1) \in Y\}$ with endpoint-zero projection $p_Y \colon E_Y \to M$, $p_Y(\alpha) = \alpha(0)$. Given a homotopy $H \colon Z \times [0,1] \to M$ and an initial lift $\alpha_z \in E_Y$ with $\alpha_z(0) = H(z,0)$, define the lift at time $s$ by the path
\[
 u\longmapsto
 \begin{cases}
 H(z,s-(1+s)u), &0\le u\le s/(1+s),\\
 \alpha_z((1+s)u-s), &s/(1+s)\le u\le1 .
 \end{cases}
\]
Here paths have the compact-open topology. The branches agree at the join, and at $s=0$ the original parametrization is recovered. This proves the Hurewicz lifting property. Evaluation at $1$, $\mathrm{ev}_1 \colon E_Y \to Y$, is a homotopy equivalence with homotopy inverse the constant-path inclusion $y \mapsto c_y$, so the fibre $\mathcal{F} = p_Y^{-1}(m_0)$ satisfies $\pi_j(\mathcal{F}, c_{m_0}) \cong \pi_{j+1}(M, Y, m_0)$ for all $j \ge 0$. In particular, $\mathcal{F}$ is $(d-2)$-connected; since $d \ge 6$, $\mathcal{F}$ is simply connected ($d - 2 \ge 4 \ge 1$), so moving basepoints introduces no ambiguity and relative cellular obstruction theory with local coefficients applies \cite[\S7.10, Theorem~7.37, p.~190 of the linked text]{DK2001}. We use the cellular argument relative to a fixed subcomplex. A section on a cell boundary, after fibre homotopy trivialization over the cell, gives its obstruction in the homotopy group of the fibre. On cells in the fixed subcomplex the obstruction is zero. The cocycle proof on each next-dimensional cell is unchanged. Changing the lift by pinching a sphere into the interior of a modifiable face adds its cellular coboundary with transport, since restriction to each incident cell counts the face with its incidence sign. Here a modifiable face means a face outside the prescribed subcomplex. Relative lifting keeps its rim fixed. Thus a zero relative class permits correction using just those faces. The primary class is independent of the initial lower lift by connectivity. The next class is for a \emph{chosen} lift.

\pagebreak
\begin{lemma}[Primary vanishing and single-sheet boundary toggle]\label{lem:boundary-toggle}
Use $M,Q,Y$ as in Lemma~\ref{lem:modules}. Let $P$ be a compact connected oriented smooth $d$-manifold with boundary a union of spheres, $W=P\times[0,1]$, and $F:W\to M$ a continuous map with $F(\bd W)\subset Y$. Assume $F_*$ on fundamental groups is onto with perfect kernel. For every $z\in Q$, assume there is a distinct boundary sphere $S_z\subset\bd P$ on which $F$ is stationary in time and maps by a diffeomorphism onto the boundary of a small round chart ball about $z$ missing the other punctures. In the application above $S_z=\bd B_{x_z}$ and this map is $g$ on that sphere. Use this notation also for general $P$, with $x_z$ a label for the sphere and $D_{x_z}$ its target ball. Prescribe the constant-path lift $s_0(w)=c_{F(w)}$ on $\bd W$.
\begin{enumerate}
  \item The primary obstruction in $H^d(W, \bd W; F^*\pi_d(M,Y))$ vanishes, so $s_0$ extends to a lift of $F$ over the relative $d$-skeleton of a smooth triangulation of $(W, \bd W)$.
  \item The secondary obstruction of any chosen $d$-skeletal lift lies in
  \begin{equation}\label{eq:top-coinv}
    H^{d+1}\bigl(W, \bd W; F^*\pi_{d+1}(M,Y)\bigr) \cong H_0\bigl(W; F^*\pi_{d+1}(M,Y)\bigr) \cong \bigoplus_{z \in Q} \F_2.
  \end{equation}
  For each $z \in Q$, modifying the boundary lift on an interior $d$-disk of a single $d$-simplex of $\bd B_{x_z} \times [0,1]$---using paths inside $D_{x_z} = g(B_{x_z})$ whose endpoints pinch off the nontrivial class of $\pi_d(\bd D_{x_z}) \cong \Z/2$---toggles the $z$-coordinate in \eqref{eq:top-coinv} while leaving all other coordinates unchanged. Consequently, after at most one such side modification above each $z \in Q$, $F$ lifts to $\widetilde{F} \colon W \to E_Y$ agreeing with $s_0$ on $P \times \{0,1\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
First check the fundamental group hypothesis in the application to $X$. Since $d \ge 6 \ge 3$, deleting the interiors of the finite balls $B_x$ leaves $\pi_1(P) \xrightarrow{\cong} \pi_1(X)$ an isomorphism, and $P \times \{0\} \hookrightarrow W$ is a homotopy equivalence. On $P \times \{0\}$, $F$ equals $h|_P$, and $h$ is homotopic to $f$ on $X$; thus $F_* \colon \pi_1(W) \to \Gamma = \pi_1(M)$ is surjective and its kernel $\ker F_*$ is isomorphic to $\ker f_*$, hence perfect by hypothesis.

In general take the pullback $\widehat W=W\times_M\widetilde M$ of $p_M$ along $F$. Projection onto $W$ is the connected finite regular covering corresponding to $\ker F_*$, with group $\Gamma$. Projection onto $\widetilde M$ is the equivariant lift $\widehat F$ of the composite through $W$. Because $\widehat{W}$ is a compact connected oriented smooth $(d+1)$-manifold with boundary $\bd \widehat{W}$ and $\Gamma$ is finite, the cochain map $\Psi \colon \Hom_\Z\bigl(C_*(\widehat{W},\bd \widehat{W}), R\bigr) \to \Hom_{\Z[\Gamma]}\bigl(C_*(\widehat{W},\bd \widehat{W}), R[\Gamma]\bigr)$ given by $\Psi(\varphi)(c) = \sum_{\gamma \in \Gamma} \varphi(\gamma^{-1}c)\gamma$ (with inverse $\Theta(\Phi)(c) = \mathrm{coeff}_1(\Phi(c))$) is an isomorphism of cochain complexes for any commutative ring $R$. By Lemma~\ref{lem:modules} and Poincar\'e--Lefschetz duality on $(\widehat{W}, \bd \widehat{W})$ \cite[Theorem~3.43, p.~254]{Hatcher2002}, the primary obstruction group is
\[
  H^d\bigl(W, \bd W; F^*\pi_d(M,Y)\bigr) \cong \bigoplus_{z \in Q} H^d(\widehat{W}, \bd \widehat{W}; \Z) \cong \bigoplus_{z \in Q} H_1(\widehat{W}; \Z) = 0,
\]
since $H_1(\widehat{W};\Z) \cong (\ker F_*)^{\mathrm{ab}} = 0$ by perfectness. This proves~(1).

For~(2), choose a lift of $F$ over $W^{(d)} \cup \bd W$ extending $s_0$. By the same duality on $(\widehat{W}, \bd \widehat{W})$ with $R = \F_2$, the obstruction cochain $\theta \in C^{d+1}\bigl(W, \bd W; F^*\pi_{d+1}(M,Y)\bigr)$ defines a class in
\[
  \bigoplus_{z \in Q} H^{d+1}(\widehat{W}, \bd \widehat{W}; \F_2) \cong \bigoplus_{z \in Q} H_0(\widehat{W}; \F_2) \cong \bigoplus_{z \in Q} \F_2,
\]
which is the group of coinvariants
\[
 H_0(W; \bigoplus_{z \in Q} \F_2[\Gamma]) \cong \bigoplus_{z \in Q} (\F_2[\Gamma])_\Gamma \cong \bigoplus_{z \in Q} \F_2
\]
via the augmentation $\varepsilon \colon \F_2[\Gamma] \to \F_2$. Explicitly, in the dual cell decomposition of $(W, \bd W)$, each top $(d+1)$-simplex $\sigma$ corresponds to an interior dual vertex $\sigma^\vee$, and each interior $d$-simplex $\tau$ corresponds to a dual edge $\tau^\vee$ between the two top simplices incident to $\tau$ with opposite induced orientations. Modifying the $d$-skeletal lift on an interior $d$-face $\tau$ by a fibre element adds an arbitrary coefficient $a$ at one endpoint of $\tau^\vee$ and $-T_\tau a$ at the other, where $T_\tau$ is parallel transport along $\tau^\vee$. Because the inclusion of the interior dual graph induces a surjection onto $\pi_1(W)$ (push loops into the interior, off the codimension-two skeleton, and straighten within the crossed simplices) and $F_*$ is onto, contracting a spanning tree of the dual graph and quotienting by the remaining loop edges imposes precisely the coinvariant relations $a \equiv \gamma a$ ($\gamma \in \Gamma$), leaving the augmentation $\sum_{\sigma \subseteq W} \varepsilon(\theta(\tilde{\sigma})) \in \bigoplus_{z \in Q} \F_2$.

Now fix $z \in Q$, write $x=x_z$, and select, after subdivision, one boundary $d$-simplex $\tau_0 \subseteq \bd B_x \times (0,1) \subseteq \bd W$. Over the round coordinate ball $D_x = g(B_x)$ around $z$, let $E_{D_x, \bd D_x}$ be the space of paths in $D_x$ ending on $\bd D_x \subseteq Y$. Endpoint evaluation $(\mathrm{ev}_0,\mathrm{ev}_1) \colon E_{D_x, \bd D_x} \to D_x \times \bd D_x$, $\alpha \mapsto (\alpha(0), \alpha(1))$, is a fibre homotopy equivalence over $D_x$ with inverse given by straight line segments in the logarithmic chart of $D_x$. Let $\Delta_0 \subseteq \Int \tau_0$ be a small closed $d$-disk. First precompose the endpoint map with a collapse of a smaller concentric disk to its centre, interpolating radially back to the identity well inside $\Delta_0$. This does not change the relative class. On that smaller disk modulo its boundary insert a sphere. In this way modify the endpoint map $(y,t) \mapsto g(y) \in \bd D_x$ on $\Delta_0$ by the generator of $\pi_d(\bd D_x) \cong \Z/2$, keeping it equal to $g(y)$ near $\bd \Delta_0$, and replace $s_0|_{\tau_0}$ by the straight segments in $D_x$ from $g(y)$ to these modified endpoints.

The face $\tau_0$ belongs to exactly one top simplex $\sigma_0$. Fix a lift of $\sigma_0$ to $\widehat W$. On its lifted face the stationary starting points under $\widehat F$ lie on the boundary of one lifted chart ball about a lift of $z$. Trivialize the path fibration up to fibre homotopy over $\sigma_0$. To compute the change in the obstruction on $\bd\sigma_0$, the two sections coincide off $\Delta_0$. The relative difference there is the sphere obtained by gluing the new disk to the reversed old disk over the common rim. By straightening in the chart and the preceding collapse this sphere in the local path fibre represents precisely the inserted element of $\pi_d(\bd D_x)$. Transport to a common starting point in the chart induces the ball-pair identification with $\pi_{d+1}(D_x,\bd D_x)$. Naturality and Lemma~\ref{lem:modules} take that class to one basis element $1\cdot\gamma_0$ in the $z$-summand of the obstruction module. Transport to the simplex basepoint can permute the sheet index, without changing the summand. The other lifts of $\sigma_0$ carry the equivariant translates of this calculation. They do not contribute extra terms to the coefficient at a fixed lift. No other top simplex changes.
Since $\varepsilon(1 \cdot \gamma_0) = 1 \in \F_2$, this toggles the $z$-coordinate in \eqref{eq:top-coinv}. Applying this insertion for each $z \in Q$ whose initial obstruction coordinate is $1$ renders the total coinvariant class zero; interior $d$-face modifications along the dual graph then eliminate the coboundary $\theta$ completely while preserving the modified boundary lift on $\bd W$, so the lift extends to $\widetilde{F} \colon W \to E_Y$.
\end{proof}

Taking path endpoints $H_Y(y,t) \coloneqq \mathrm{ev}_1\bigl(\widetilde{F}(y,t)\bigr)$ for $(y,t) \in P \times [0,1]$ produces a continuous homotopy $H_Y \colon P \times [0,1] \to Y$ from $h|_P$ to $g|_P$. On each side $\bd B_x \times [0,1]$ ($x \in D$), identifying $\bd B_x$ with $\bd D_x \cong S^{d-1}$ via the diffeomorphism $g|_{\bd B_x}$ (which eliminates any local orientation sign of $dg_x$), $t \mapsto H_Y(\cdot,t)|_{\bd B_x}$ defines a loop in the degree-$1$ component $\Map_1(S^{d-1}, S^{d-1})$ based at $\id_{S^{d-1}}$.

\begin{lemma}[Full turn in the sphere mapping space]\label{lem:hopf-turn}
For every $d \ge 4$, $\pi_1\bigl(\Map_1(S^{d-1}, S^{d-1}), \id\bigr) \cong \Z/2$, and its nontrivial element is represented by the loop $\theta \mapsto R_\theta$ ($\theta \in [0,2\pi]$) rotating a fixed $2$-dimensional coordinate plane through one full turn while fixing its orthogonal complement $\R^{d-2}$.
\end{lemma}

\begin{proof}
Evaluate maps in $\Map_1(S^{d-1}, S^{d-1})$ at a pole $e_d \in S^{d-1}$ to obtain a fibration $\Map_*^1(S^{d-1}, S^{d-1}) \to \Map_1(S^{d-1}, S^{d-1}) \to S^{d-1}$. Because $d - 1 \ge 3$, $\pi_1(S^{d-1}) = \pi_2(S^{d-1}) = 0$, so inclusion induces $\pi_1\bigl(\Map_*^1(S^{d-1}, S^{d-1}), \id\bigr) \xrightarrow{\cong} \pi_1\bigl(\Map_1(S^{d-1}, S^{d-1}), \id\bigr)$. Using the loop-space structure on $\Map_*(S^{d-1}, S^{d-1}) = \Omega^{d-1} S^{d-1}$, translating from the degree-$1$ component to the degree-$0$ component identifies this fundamental group with $\pi_1(\Omega_0^{d-1} S^{d-1}) \cong \pi_d(S^{d-1}) \cong \Z/2$ \cite[Corollary~4J.4, p.~474]{Hatcher2002}.

To check directly that the coordinate-plane rotation loop, defined by $\mu(u, (b_0, w_0)) = (u b_0, w_0)$ for $u \in S^1 \subseteq \C$ and $(b_0, w_0) \in S^{d-1} \subseteq \C \oplus \R^{d-2}$, is not homotopic to the constant loop $\mu_0(u, (b_0, w_0)) = (b_0, w_0)$, apply the Hopf construction $H(\mu) \colon S^1 * S^{d-1} \to \Sigma S^{d-1}$ \cite[Ch.~16, \S6, pp.~225--227]{Husemoller1994}. Identifying the join $S^1 * S^{d-1}$ with the unit sphere $S^{d+1} \subseteq \C \oplus \C \oplus \R^{d-2}$ via $a = (\cos s)u$ and $(b,w) = (\sin s)(b_0,w_0)$ ($s \in [0,\pi/2]$, $|a|^2 + |b|^2 + |w|^2 = 1$), the map $H(\mu) \colon S^{d+1} \to S^d \subseteq \C \oplus \R^{d-2} \oplus \R$ is given by
\[
  H(\mu)(a,b,w) = \bigl(2ab,\ 2|a|w,\ |a|^2 - |b|^2 - |w|^2\bigr),
\]
which satisfies $|2ab|^2 + 4|a|^2|w|^2 + (|a|^2 - |b|^2 - |w|^2)^2 = (|a|^2 + |b|^2 + |w|^2)^2 = 1$. Any homotopy of loops $\mu_t \colon S^1 \times S^{d-1} \to S^{d-1}$ induces a homotopy $H(\mu_t) \colon S^{d+1} \to S^d$, and for the constant loop $\mu_0$, $H(\mu_0)(a,b,w) = (2|a|b, 2|a|w, |a|^2 - |b|^2 - |w|^2)$ depends only on $(|a|,b,w)$, factoring through the contractible closed hemisphere $\{|a| \ge 0\} \cong D^{d+1}$ and hence representing $0 \in \pi_{d+1}(S^d)$.

For $H(\mu)$, linearly interpolate on $S^{d+1}$ for $\tau \in [0,1]$:
\[
  V_\tau(a,b,w) = \Bigl(2ab,\ \bigl((1-\tau)2|a| + \tau\bigr)w,\ |a|^2 - |b|^2 - (1-\tau)|w|^2\Bigr).
\]
At $\tau = 0$, $|V_0| \equiv 1$; for $\tau \in (0,1]$, $((1-\tau)2|a| + \tau) \ge \tau > 0$, so $V_\tau(a,b,w) = 0$ would force $w = 0$ and then $2ab = 0$ and $|a|^2 - |b|^2 = 0$ with $|a|^2 + |b|^2 = 1$, which is impossible. Normalizing $V_\tau/|V_\tau|$ homotopes $H(\mu)$ to $V_1/|V_1|$, where $V_1(a,b,w) = (2ab, w, |a|^2 - |b|^2)$. Writing $r = \sqrt{|a|^2 + |b|^2}$ and $(\tilde{a},\tilde{b}) = (a/r, b/r) \in S^3$ for $r > 0$, up to permuting the last $\R$ and $\R^{d-2}$ factors of $S^d$ we have $V_1(a,b,w) = \bigl(r^2 \eta'(\tilde{a},\tilde{b}), w\bigr)$, where $\eta'(\tilde{a},\tilde{b}) = (2\tilde{a}\tilde{b}, |\tilde{a}|^2 - |\tilde{b}|^2) \in S^2$ is the standard Hopf map precomposed with the diffeomorphism $(\tilde{a},\tilde{b}) \mapsto (\tilde{a}, \bar{\tilde{b}})$ of $S^3$. Linearly interpolating the radial factor $((1-\sigma)r^2 + \sigma r)\eta'(\tilde{a},\tilde{b})$ ($\sigma \in [0,1]$, extended continuously by $0$ at $r=0$, never vanishing since $r=0$ implies $|w|=1$) and normalizing yields $(r\eta'(\tilde{a},\tilde{b}), w)$, the $(d-2)$-fold suspension $\Sigma^{d-2}\eta' \colon S^{d+1} \to S^d$, which represents the nonzero generator of $\pi_{d+1}(S^d) \cong \Z/2$ \cite[Corollary~4J.4, p.~474]{Hatcher2002}. Thus $H(\mu)$ is essential, and $\theta \mapsto R_\theta$ generates $\pi_1\bigl(\Map_1(S^{d-1}, S^{d-1}), \id\bigr)$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:criterion}]
Select one logarithmic coordinate from row~$1$ and one from row~$2$ ($n \ge 2$). By Lemma~\ref{lem:hopf-turn}, on each side $\bd B_x \times [0,1]$ ($x \in D$), the loop $t \mapsto H_Y(\cdot,t)|_{\bd B_x}$ in $\Map(\bd B_x, \bd D_x)$ is homotopic rel $\{0,1\}$ either to the stationary loop $t \mapsto g|_{\bd B_x}$ or to the single full-turn loop in the chosen two-coordinate plane. Using homotopy extension inside $Y$ on $(P \times [0,1], P \times \{0,1\})$, we may assume $H_Y(\cdot,t)|_{\bd B_x}$ equals this standard representative on each $\bd B_x \times [0,1]$.

For $0 \le \theta \le \pi/2$, factor a quarter turn in the chosen coordinate plane into three cross-row transvections:
\begin{equation}\label{eq:quarter-turn}
  \begin{pmatrix} \cos\theta & -\sin\theta \\ \sin\theta & \cos\theta \end{pmatrix}
  = E_{12}\bigl(-\tan(\theta/2)\bigr)\, E_{21}(\sin\theta)\, E_{12}\bigl(-\tan(\theta/2)\bigr).
\end{equation}
On each ball $B_x$ where the full turn was selected, fix a smooth spatial cutoff $\chi_x \colon X \to [0,1]$ equal to $1$ on $B_x$ and supported inside the slightly larger sub-ball $B_x' \subseteq U_x$ prepared at the start of Section~\ref{sec:lifting}. Concatenate four consecutive quarter turns ($t \in [0,1]$ split into four subintervals of length $1/4$), implementing each of the three factors in \eqref{eq:quarter-turn} from right to left by Lemma~\ref{lem:shear} with coefficient multiplied by $\chi_x$ (holding completed quarters at $\theta = \pi/2$ and future quarters at $\theta = 0$). Parametrize each angle smoothly from $0$ to $\pi/2$ with all positive-order derivatives zero at both ends, and choose this same clock in the representative for the side. For example, integrate a positive smooth bump flat at the endpoints and normalize its integral. This produces a smooth path of smooth maps $h_t \colon X \to M$ ($t \in [0,1]$) with $h_0 = h$ such that $h_t \pairmove h$ in $C^\infty(X,K)$ for every $t \in [0,1]$. Because paired operations preserve $Q$-preimages, $h_t^{-1}(Q) = h^{-1}(Q) = D$, so $h_t(P) \subseteq Y$ for all $t \in [0,1]$. Moreover, on each $\bd B_x$ ($\chi_x = 1$), $h_t|_{\bd B_x} = H_Y(\cdot,t)|_{\bd B_x}$, and at $t = 1$ we have $h_1 \pairmove h$ in $C^\infty(X,K)$ and $h_1|_{B_x} = h|_{B_x} = g|_{B_x}$ on every ball $B_x$ (since the four quarter turns multiply to $I_d$ where $\chi_x = 1$). On the cutoff annulus $B_x' \setminus B_x$, $h_1$ need not equal $h$: for example, where $\chi_x = 1/2$, one completed quarter \eqref{eq:quarter-turn} at $\theta = \pi/2$ evaluates to $\bigl(\begin{smallmatrix} 3/4 & -7/8 \\ 1/2 & 3/4 \end{smallmatrix}\bigr)$, whose fourth power is $\bigl(\begin{smallmatrix} -31/32 & -21/64 \\ 3/16 & -31/32 \end{smallmatrix}\bigr) \neq I_2$.

We therefore work directly from the endpoint $h_1$. On $P$, concatenate the reversed path $t \mapsto h_{1-t}|_P$ (from $h_1|_P$ to $h|_P$ inside $Y$) with $H_Y$ (from $h|_P$ to $g|_P$ inside $Y$). On each side $\bd B_x$, the concatenated loop retraces itself ($\gamma_x^{-1} * \gamma_x$) and contracts rel $\{0,1\}$ in $\Map(\bd B_x, \bd D_x) \subseteq \Map(\bd B_x, Y)$. Homotopy extension in $Y$ relative to $P \times \{0,1\}$ yields a homotopy $\widehat{H}_Y \colon P \times [0,1] \to Y$ from $h_1|_P$ to $g|_P$ that is stationary (equal to $g|_{\bd B_x}$) on $\bigcup_{x \in D} \bd B_x \times [0,1]$. Extending $\widehat{H}_Y$ over $\bigcup_{x \in D} B_x \times [0,1]$ by the stationary map $(y,t) \mapsto g(y)$ defines a homotopy $\widehat{H} \colon X \times [0,1] \to M$ between the smooth maps $h_1$ and $g$ that is stationary on the open neighborhood $\bigcup_{x \in D} \Int B_x$ of $D$ and maps $(X \setminus D) \times [0,1]$ into $Y$. Lemma~\ref{lem:open}(3) gives $h_1 \pairmove g$ in $C^\infty(X,K)$, whence $f \pairmove h \pairmove h_1 \pairmove g$ in $C^\infty(X,K)$.
\end{proof}

\begin{remark}[Exact determinant versus local degree, and sheet counts]\label{rem:radial-det}
Condition~(3) in Theorem~\ref{thm:criterion} cannot be weakened from $\det(dg_x \circ df_x^{-1}) = 1$ to equality of local orientation signs $\sgn \det(dg_x \circ df_x^{-1}) = +1$. Indeed, precomposing $\id_M$ with the time-$1$ flow of a smooth vector field equal to the radial field $y$ near a single central point $z \in Q$ and cut off inside its coordinate chart produces a diffeomorphism $g \colon M \to M$ fixing $Q$ pointwise and isotopic to $\id_M$ rel $Q$ (hence sharing local degree $+1$ at every $z \in Q$), yet $\det(dg_z) = e^d \neq 1$, so $\id_M \not\pairmove g$ even in $C(M,K)$.

In Lemma~\ref{lem:boundary-toggle}(2), parity matters over each $z\in Q$. A single insertion suffices to change a coordinate. Any odd number of insertions there has the same effect. For $n = 2$ and $K = \SU(2)$, $\Gamma = \{1\}$ and $|Q| = 4$, giving four separate coordinates in \eqref{eq:top-coinv} with one lift each. For $n = 2$ and $K = \SO(3)$, $|Q| = 1$ and $|\Gamma| = 4$, so \eqref{eq:top-coinv} has a single $\F_2$ coordinate: a coefficient equal to the sum of all four basis elements at one chosen lifted simplex has augmentation $4 \equiv 0 \pmod 2$. One base insertion gives a single basis element at that simplex. Equivariance prescribes its translates at the other lifted simplices.
\end{remark}

\section{Compact connected Lie groups and finite quotients}\label{sec:compact}

Let $F_n$ have ordered basis $x_1,\dots,x_n$ ($n \ge 1$), and write $\gamma_1 F_n = F_n$ and $\gamma_{j+1} F_n = [\gamma_j F_n, F_n]$ for its lower central series.

\begin{lemma}[Lower central normalization and smash-power nullhomotopy]\label{lem:normalize}
Let $R \in F_n^n$ ($n \ge 1$) have exponent matrix $E$ satisfying $|\det E| = 1$.
\begin{enumerate}
  \item For every integer $c \ge 2$, a finite sequence of ordinary Andrews--Curtis moves in $F_n$ transforms $R$ into a tuple $R'=(R_1',\dots,R_n') \in F_n^n$ of the form $R_i' = x_i e_i$ with $e_i \in \gamma_c F_n$ ($1 \le i \le n$).
  \item Let $K$ be any connected Lie group, $L = K/Z(K)$, and $\pi \colon K^n \to L^n$ the quotient map. If $c > n \dim L$, then the word map of $R'$ on $K^n$ has the form $R'(x) = x\,\delta(\pi(x))$ for a smooth map $\delta \colon L^n \to K^n$ with $\delta(1) = 1$ that is based nullhomotopic as a pointed map $(L^n, 1) \to (K^n, 1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Because $\GL_n(\Z)$ is generated by row sign changes, row transpositions, and elementary row additions, the corresponding moves in $F_n$ reduce $E$ to $I_n$, establishing~(1) for $c = 2$ (with $R_1' = x_1$ and $e_1 = 1$ when $n = 1$). Suppose inductively that $r=(r_1,\dots,r_n) \in F_n^n$ satisfies $r_i = x_i e_i$ with $e_i \in \gamma_j F_n$ for some $j \ge 2$. The central quotient $\gamma_j F_n / \gamma_{j+1} F_n$ is generated as an abelian group by the cosets of $[u, x_l] = u x_l u^{-1} x_l^{-1}$ with $u \in \gamma_{j-1} F_n$ and $1 \le l \le n$. Because $e_l \in \gamma_j F_n$ is central modulo $\gamma_{j+1} F_n$, substituting $r_l = x_l e_l$ gives $[u, r_l] \equiv [u, x_l] \pmod{\gamma_{j+1} F_n}$, and the commutator identity $[u^{-1}, r_l] = u^{-1}[u, r_l]^{-1}u$ together with centrality of $[u, r_l] \in \gamma_j F_n$ modulo $\gamma_{j+1} F_n$ gives $[u^{-1}, r_l] \equiv [u, x_l]^{-1} \pmod{\gamma_{j+1} F_n}$. When $l = i$, conjugating $r_i$ by $u^{\pm 1}$ yields $u^{\pm 1} r_i u^{\mp 1} = [u^{\pm 1}, r_i] r_i \equiv x_i(e_i [u, x_i]^{\pm 1}) \pmod{\gamma_{j+1} F_n}$; when $l \neq i$, the free-group paired move $r_i \mapsto r_i (u^{\pm 1} r_l u^{\mp 1}) r_l^{-1}$ appends $[u^{\pm 1}, r_l]$ to $r_i$ while leaving $r_l$ and all other rows unchanged. Clearing $e_1,\dots,e_n$ modulo $\gamma_{j+1} F_n$ advances $j$ to $j+1$. Only finitely many layers are used for each chosen $c$.

For~(2), each $e_i \in \gamma_c F_n$ is a finite product of conjugates $w [u_1,\dots,u_c]^{\pm 1} w^{-1}$ of left-normed $c$-fold commutators $[u_1,\dots,u_c] = [[[u_1,u_2],u_3],\dots,u_c]$ with $w, u_1,\dots,u_c \in F_n$. On $K^c$, the $c$-fold commutator $C_c(g_1,\dots,g_c) \in K$ is unchanged when any input $g_r$ is multiplied by an element of $Z(K)$, and equals $1 \in K$ whenever any $g_r \in Z(K)$. Since $Z(K)$ is a closed normal Lie subgroup of $K$, $L = K/Z(K)$ is a connected smooth Lie group, $\pi \colon K^n \to L^n$ is a smooth surjective submersion, and $C_c$ descends to a pointed continuous map $\widehat{C}_c \colon (L,1)^{\wedge c} \to (K,1)$ on the $c$-fold smash product. Conjugation on $K$ likewise factors through $L \times K \to K$, $(\bar{g}, k) \mapsto g k g^{-1}$, fixing $1 \in K$. Hence $x^{-1}R'(x) = \delta(\pi(x))$ for a uniquely determined map $\delta \colon L^n \to K^n$ with $\delta(1) = 1$, which is smooth because $\pi$ is a smooth surjective submersion.

If $\dim L = 0$, then $L = \{1\}$ by connectedness and $\delta \equiv 1$. Assume $\dim L \ge 1$. By Iwasawa's theorem \cite[Theorem~6]{Iwasawa1949}, as recalled in \cite[Remark~2 after Theorem~21.7, p.~116]{Milnor1963}, $L$ deformation retracts onto a compact subgroup $K_L$. The retraction fixes $1$. Triangulating the compact connected manifold $K_L$ with $1$ as a vertex and collapsing a maximal tree in its $1$-skeleton produces a finite pointed CW complex $(X_1, *)$ pointed-homotopy-equivalent to $(L,1)$ and possessing a single $0$-cell $*$. Because $[0,1]$ is locally compact, the pointed homotopy equivalence $(L,1) \simeq (X_1,*)$ induces a pointed homotopy equivalence $(L,1)^{\wedge c} \simeq (X_1,*)^{\wedge c}$, and the finite CW complex $(X_1,*)^{\wedge c}$ has no cells in dimensions $1,\dots,c-1$ (every non-basepoint cell has dimension $k_1 + \dots + k_c \ge c$). Hence $(L,1)^{\wedge c}$ is $(c-1)$-connected. Since $(L^n, 1)$ is pointed-homotopy-equivalent to the compact $n \dim K_L$-manifold $(K_L^n, 1)$ of CW dimension $n \dim K_L \le n \dim L \le c - 1$, cellular approximation implies that every pointed word-tuple evaluation $(L^n, 1) \to (L,1)^{\wedge c}$ is based nullhomotopic. Composing with $\widehat{C}_c$ and combining the factors via products, inverses, and $L$-conjugations supplies a pointed nullhomotopy of $\delta \colon (L^n, 1) \to (K^n, 1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:words}]
Every elementary Andrews--Curtis move in $C(K^n,K)$ and its inverse preserve simultaneous identity at each input $x \in K^n$: $u(x) = 1 \iff u^{\mathrm{new}}(x) = 1$. Since $\id^{-1}(1) = \{1\}$, (a) implies (d), while (b) trivially implies (a).

Assume~(d): $R^{-1}(1) = \{1\}$ on $K^n$, which means $\Hom(H_R, K) = \{1\}$ upon identifying homomorphisms $H_R \to K$ with their generator tuples in $K^n$. Because $K$ is nontrivial, compact, and connected, the closure of a nonconstant one-parameter subgroup in $K$ is a torus of positive dimension, so $K$ contains an embedded circle $S^1$. If $|\det E| \neq 1$, the finitely generated abelianization $H_R^{\mathrm{ab}} \cong \Z^n / E^T \Z^n$ would be nontrivial and therefore admit a surjection onto $\Z/p\Z$ for some prime $p$, yielding via $\Z/p\Z \hookrightarrow S^1 \subseteq K$ a nontrivial homomorphism $H_R \to K$, contradicting~(d). Thus $|\det E| = 1$.

For any group $K$ and any tuple $R \in F_n^n$ with $|\det E| = 1$, we claim that composition with $K \to K/Z(K)$ induces a bijection $\Hom(H_R, K) \xrightarrow{\sim} \Hom(H_R, K/Z(K))$. Indeed, given any homomorphism $\bar{\rho} \colon H_R \to K/Z(K)$, choose arbitrary lifts $x = (x_1,\dots,x_n) \in K^n$ of $\bigl(\bar{\rho}(\bar{x}_1),\dots,\bar{\rho}(\bar{x}_n)\bigr)$. Because $\bar{\rho}$ kills each $R_i$ in $K/Z(K)$, the error tuple $R(x)$ lies in $Z(K)^n$. For any central tuple $z = (z_1,\dots,z_n) \in Z(K)^n$, pulling central factors across each word gives
\begin{equation}\label{eq:central-shift}
  R(z_1 x_1,\dots,z_n x_n) = E(z)\,R(x), \qquad E(z)_i = \prod_{j=1}^n z_j^{E_{ij}}.
\end{equation}
Since $E \in \GL_n(\Z)$ has an integral inverse $E^{-1} \in \GL_n(\Z)$, the endomorphism $E$ of the abelian group $Z(K)^n$ (whether $Z(K)$ is connected or disconnected) is an automorphism with inverse $E^{-1}$. Consequently, $z = E^{-1}(R(x)^{-1}) \in Z(K)^n$ is the unique central tuple satisfying $R(zx) = 1$, so $\bar{\rho}$ lifts to a unique homomorphism $\rho \colon H_R \to K$. In particular, the trivial homomorphism $H_R \to K/Z(K)$ lifts uniquely to $1 \in K^n$, proving both (d)$\implies$(c) and the equivalence of (c) and (d) once $|\det E| = 1$. (Note also directly from~(a) that at $1 \in K^n$, $dR_1 = E \otimes I_{\dim K}$, while inversions, transpositions, row multiplications, and even continuous conjugations act on the differential at $1$ with determinant $\pm 1$ since $\det(\Ad_{p(1)}) = 1$, forcing $|\det E|^{\dim K} = 1$ and hence $|\det E| = 1$.)

Now assume~(c). Apply Lemma~\ref{lem:normalize} with $c > n \dim K \ge n \dim(K/Z(K))$ to obtain $R' \in F_n^n$ with $R \AC R'$ in $F_n$ (hence $R \AC R'$ in $C^\infty(K^n,K)$) and $R_i' = x_i e_i$, $e_i \in \gamma_c F_n$. If $n = 1$, then $\gamma_2 F_1 = \{1\}$ and $R' = (x_1) = \id$; if $K$ is abelian, every $e_i$ evaluates to $1$ on $K^n$ and again $R' = \id$. Suppose $n \ge 2$ and $K$ is nonabelian. Average an inner product over $K$. The orthogonal complement of an ideal is again an ideal by invariance and commutes with it. Splitting off the centre and then minimal nonzero ideals of the complement gives
$\Lie = \mathfrak{z}(\Lie) \oplus \mathfrak{s}_1 \oplus \dots \oplus \mathfrak{s}_m$ ($m \ge 1$) as an $\Ad(K)$-invariant orthogonal direct sum. Indeed an abelian summand would be central, and any ideal of a summand is an ideal of the whole algebra. Each $\mathfrak s_r$ is therefore nonabelian simple. Its simply connected integration is compact by \cite[Corollary~21.5]{Milnor1963} applied to the induced bi-invariant metric. For each $r \in \{1,\dots,m\}$, let $\widetilde{S}_r$ be the compact simply connected simple Lie group with Lie algebra $\mathfrak{s}_r$, let $L_r = \widetilde{S}_r / Z(\widetilde{S}_r) \cong \mathrm{Int}(\mathfrak{s}_r)$ be its centerless simple adjoint quotient with finite covering $q_r \colon \widetilde{S}_r \to L_r$, and let $\varphi_r \colon \widetilde{S}_r \to K$ integrate $\mathfrak{s}_r \hookrightarrow \Lie$. Because $K$ is connected, $\ker(\Ad \colon K \to \Aut(\Lie)) = Z(K)$, and restricting $\Ad_g$ to $(\mathfrak{s}_1,\dots,\mathfrak{s}_m)$ defines a homomorphism $\Psi = (\pi_1,\dots,\pi_m) \colon K \to \prod_{r=1}^m L_r$ with kernel $Z(K)$. This map is onto because exponentials in one ideal act trivially on the others and generate all inner automorphisms of that ideal. Thus it induces a Lie group isomorphism $L = K/Z(K) \xrightarrow{\cong} \prod_{r=1}^m L_r$.

For each factor $L_r$, the inclusion $L_r \hookrightarrow L$ and condition~(c) force every homomorphism $H_R \to L_r$ to be trivial. Since $\ncl{R'} = \ncl{R}$ in $F_n$, the induced word map $R'_{L_r} \colon L_r^n \to L_r^n$ satisfies $(R'_{L_r})^{-1}(1) = \{1\} = Z(L_r)^n$. Because $R'$ has exponent matrix $I_n$, its differential at $1$ is $d(R'_{L_r})_1 = I_{n \dim L_r}$, and Lemma~\ref{lem:normalize}(2) applied to $L_r$ ($c > n \dim L_r$) yields a based nullhomotopy of $y \mapsto y^{-1} R'_{L_r}(y)$, hence a homotopy from $R'_{L_r}$ to $\id_{L_r^n}$ fixing $\{1\}$. Applying Theorem~\ref{thm:criterion} on $X = M_r = L_r^n$ with $f = \id_{L_r^n}$ (whose induced map on $\pi_1(L_r^n)$ is the identity, onto with trivial perfect kernel) and $g = R'_{L_r}$, and reversing the sequence, gives smooth paired operations on $L_r^n$ taking $R'_{L_r}$ to $\id_{L_r^n}$ via smooth nullhomotopic maps $\bar{p},\bar{q} \colon L_r^n \to L_r$.

For each such operation in factor $r$, the pullbacks $\bar{p} \circ \pi_r^n, \bar{q} \circ \pi_r^n \colon K^n \to L_r$ are smooth and nullhomotopic, hence lift smoothly across the finite covering $q_r \colon \widetilde{S}_r \to L_r$ to maps $\tilde{p}, \tilde{q} \colon K^n \to \widetilde{S}_r$, which are nullhomotopic in connected $\widetilde{S}_r$ by homotopy lifting. Set $p = \varphi_r \circ \tilde{p}$ and $q = \varphi_r \circ \tilde{q} \in C^\infty(K^n,K)$. Under $\pi_r$, $p$ and $q$ project to $\bar{p} \circ \pi_r^n$ and $\bar{q} \circ \pi_r^n$, executing the desired paired step on $\pi_r^n(u)$; for every $s \neq r$, $[\mathfrak{s}_r, \mathfrak{s}_s] = \{0\}$ implies $\pi_s \circ \varphi_r \equiv 1$, so $\pi_s^n(u)$ is untouched. Moreover every paired factor $(p u_j p^{-1})(q u_j^{-1} q^{-1}) = p(u_j p^{-1} q u_j^{-1})q^{-1}$ has trivial abelianization. Because $x_i^{-1} R_i'(x) = e_i(x) \in [K,K]$ initially, executing the lifted sequences successively for $r = 1,\dots,m$ produces a smooth tuple $u^{\mathrm{fin}} \colon K^n \to K^n$ with $R' \pairmove u^{\mathrm{fin}}$ in $C^\infty(K^n,K)$ such that $\Psi\bigl(x_i^{-1} u_i^{\mathrm{fin}}(x)\bigr) = 1$ (so $x_i^{-1} u_i^{\mathrm{fin}}(x) \in Z(K)$) and $x_i^{-1} u_i^{\mathrm{fin}}(x) \in [K,K]$ for all $x \in K^n$. For clarity, the simply connected cover of $K$ is the product of a vector group and the $\widetilde S_r$ by the direct sum decomposition. Each $\widetilde S_r$ is perfect. Indeed for any noncentral $a$, the product map \eqref{eq:local-prod} with $p$ near $q$ has image containing a neighborhood of $1$ in that group, by the proof of Lemma~\ref{lem:open}. Its values are products of conjugates of commutators. Connectedness now gives perfectness. Passing the commutator subgroup through the covering epimorphism yields $[K,K] = \varphi_1(\widetilde{S}_1)\cdots\varphi_m(\widetilde{S}_m)$. This is a compact connected semisimple Lie group, so $Z(K) \cap [K,K] \subseteq Z([K,K])$ is finite. At $x = 1 \in K^n$, $R'(1) = 1$ and paired operations fix $1$, so $u^{\mathrm{fin}}(1) = 1$. By connectedness of $K^n$, $x_i^{-1} u_i^{\mathrm{fin}}(x) = 1$ for all $x \in K^n$; thus $R' \pairmove \id$ and $R \AC \id$ in $C^\infty(K^n,K)$, proving (c)$\implies$(b).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:all-compact}]
If $H_R$ admits a nontrivial finite quotient $B$, the left regular permutation representation embeds $B$ faithfully into the compact connected unitary group $K = \U(|B|)$, violating condition~(d) of Theorem~\ref{thm:words}. Conversely, suppose $H_R$ has no nontrivial finite quotient. Then the finitely generated abelian group $H_R^{\mathrm{ab}}$ has no nontrivial finite quotient and so vanishes, giving $|\det E| = 1$. For any compact connected Lie group $K$, the image of any homomorphism $H_R \to K/Z(K) \cong \Ad(K) \subseteq \GL(\Lie)$ is a finitely generated linear group over $\R$, hence residually finite by Mal'cev's theorem \cite{Malcev1940} (see \cite[p.~1]{Nica2013}). Having no nontrivial finite quotient, that image is trivial, establishing condition~(c) of Theorem~\ref{thm:words} for every $K$.
\end{proof}

\begin{corollary}[Universal parameter pullback]\label{cor:pullback}
For a fixed nontrivial compact connected Lie group $K$ and $R \in F_n^n$, condition~(a) of Theorem~\ref{thm:words} holds if and only if $R \circ f \AC f$ in $C(S,K)$ for every topological space $S$ and every continuous map $f \colon S \to K^n$ (and similarly in $C^\infty(S,K)$ for every smooth manifold $S$ and smooth $f \colon S \to K^n$). In particular, if $\ncl{R} = F_n$, then $R \circ f \AC f$ holds for every $K$, $S$, and $f$.
\end{corollary}

\begin{proof}
Precomposing every conjugator in a sequence witnessing $R \AC \id$ on $K^n$ with $f \colon S \to K^n$ yields $R \circ f \AC f$ on $S$; the converse takes $S = K^n$ and $f = \id$. When $\ncl{R} = F_n$, $H_R = \{1\}$ has no nontrivial finite quotients and Corollary~\ref{cor:all-compact} applies.
\end{proof}

\begin{example}[Unimodularity versus lifting and central fibres]\label{ex:quaternions}
Unimodularity alone does not suffice in Theorem~\ref{thm:words}: the pair $R = \bigl(x^2 y^{-3},\allowbreak y^3(xy^{-1})^{-5}\bigr) \in F_2^2$ has exponent matrix $E = \bigl(\begin{smallmatrix} 2 & -3 \\ -5 & 8 \end{smallmatrix}\bigr)$ of determinant $16 - 15 = 1$, yet setting $u = \cos(\pi/5)$ and choosing unit quaternions
\[
  x = \mathbf{i}, \qquad y = \tfrac{1}{2} + u\mathbf{i} + \sqrt{\tfrac{3}{4}-u^2}\,\mathbf{j} \in \SU(2)
\]
gives $\operatorname{Re}(y) = 1/2$, $\operatorname{Re}(xy^{-1}) = u = \cos(\pi/5)$, and hence $x^2 = y^3 = (xy^{-1})^5 = -1$, so $R(x,y) = (1,1)$ with $(x,y) \neq (1,1)$ (compare \cite[(4.1), p.~4]{Barez2026} with $p=x$, $q=y^{-1}$). Thus $R \not\AC \id$ in $C(\SU(2)^2, \SU(2))$. Similarly, over $\SL_2(\F_5)$ (order $120$), $R$ takes central values $\{\pm I\}^2$ at $484$ pairs, which collapse under the unique central sign correction $E^{-1} = \bigl(\begin{smallmatrix} 8 & 3 \\ 5 & 2 \end{smallmatrix}\bigr)$ of \eqref{eq:central-shift} to $121$ exact solutions of $R(x,y) = (I,I)$.

When $|\det E| \neq 1$, the correspondence in \eqref{eq:central-shift} can fail to be bijective. Take $n = 1$ and $R = (x_1^2)$ ($\det E = 2$, $H_R = \Z/2\Z$). A half-turn in $\SO(3) = \SU(2)/\{\pm 1\}$ defines a nontrivial homomorphism $H_R \to \SO(3)$ with no homomorphism lift to $\SU(2)$ because both of its preimages in $\SU(2)$ have order~$4$. Here condition~(d) on $\SU(2)$ nevertheless fails directly at $x_1 = -1 \in Z(\SU(2))$, matching condition~(c).
\end{example}

\begin{proposition}[Higman's presentation and non-descent to $F_n$]\label{prop:higman}
Consider Higman's balanced four-generator presentation \cite{Higman1951} defined by $R_{\mathrm{Hig}} = (R_1,R_2,R_3,R_4) \in F_4^4$ with
\begin{equation}\label{eq:higman}
  R_i = x_i x_{i+1} x_i^{-1} x_{i+1}^{-2} \qquad (i \in \Z/4\Z).
\end{equation}
Then $R_{\mathrm{Hig}} \AC \id$ in $C^\infty(K^4,K)$ for every nontrivial compact connected Lie group $K$, yet $H_{R_{\mathrm{Hig}}}$ is infinite, so $R_{\mathrm{Hig}}$ is neither ordinarily nor stably Andrews--Curtis equivalent to $(x_1,x_2,x_3,x_4)$ in $F_4$.
\end{proposition}

\begin{proof}
For the cyclic presentation in this convention see also \cite[p.~1]{Martin2016}. Suppose $\phi \colon H_{R_{\mathrm{Hig}}} \to B$ is a homomorphism to a finite group $B$, and write $b_i = \phi(\bar{x}_i)$. Because $b_i b_{i+1} b_i^{-1} = b_{i+1}^2$, conjugation by $b_i$ squares $b_{i+1}$; if $m_i = \operatorname{ord}(b_i)$, then $b_{i+1}$ and $b_{i+1}^2$ have equal order $m_{i+1}$, so every $m_i$ is odd. If not all $m_i$ equal $1$, let $p$ be the least prime dividing $m_1 m_2 m_3 m_4$, say $p \mid m_{i+1}$. Since $b_i^{m_i} = 1$, we have $b_{i+1}^{2^{m_i}} = b_i^{m_i} b_{i+1} b_i^{-m_i} = b_{i+1}$, so $p \mid (2^{m_i} - 1)$. The multiplicative order $r$ of $2$ modulo $p$ therefore divides $\gcd(m_i, p-1)$. Because $p$ is the smallest prime factor of $m_1 m_2 m_3 m_4$ and every prime factor of $r$ divides $m_i$ while being strictly smaller than $p$, we obtain $r = 1$, whence $p \mid (2^1 - 1) = 1$, a contradiction. Thus $H_{R_{\mathrm{Hig}}}$ has no nontrivial finite quotients, and Corollary~\ref{cor:all-compact} gives $R_{\mathrm{Hig}} \AC \id$ in $C^\infty(K^4,K)$ for every nontrivial compact connected Lie group $K$.

To see self-containedly that $H_{R_{\mathrm{Hig}}}$ is infinite, let $B(a,b) = \langle a,b \mid a b a^{-1} = b^2 \rangle$. Mapping $a \mapsto (t \mapsto 2t)$ and $b \mapsto (t \mapsto t+1)$ in the real affine group shows that $a$ and $b$ have infinite order in $B(a,b)$. Hence the three-generator group $C_{123} = \langle x_1,x_2,x_3 \mid R_1, R_2 \rangle$ is the amalgamated free product $B(x_1,x_2) *_{\langle x_2 \rangle} B(x_2,x_3)$ along the infinite cyclic subgroup $\langle x_2 \rangle$. In the first factor $B(x_1,x_2)$, no nonzero power $x_1^k$ ($k \neq 0$) lies in $\langle x_2 \rangle$ (since $t \mapsto 2^k t$ is not a nontrivial translation); in the second factor $B(x_2,x_3)$, abelianizing sends $x_2 \mapsto \bar{x}_2$ of infinite order and $x_3 \mapsto 0$, so no nonzero power $x_3^k$ ($k \neq 0$) lies in $\langle x_2 \rangle$. By the normal form theorem for amalgamated free products \cite[Ch.~I, \S1.2, Theorem~1 and its remark]{Serre1980}, every alternating word $x_1^{k_1} x_3^{l_1} \cdots x_1^{k_s} x_3^{l_s}$ with nonzero exponents is nontrivial in $C_{123}$, so $\langle x_1, x_3 \rangle \le C_{123}$ is free of rank~$2$. Symmetrically, in $C_{341} = \langle x_3,x_4,x_1 \mid R_3, R_4 \rangle$, the subgroup $\langle x_1, x_3 \rangle$ is free of rank~$2$. Therefore $H_{R_{\mathrm{Hig}}} \cong C_{123} *_{F(x_1,x_3)} C_{341}$ contains $C_{123}$ faithfully \cite[Ch.~I, \S1.2]{Serre1980} and is infinite. Since ordinary and stabilized Andrews--Curtis moves in free groups preserve the isomorphism type of the presented group, $R_{\mathrm{Hig}}$ cannot be reduced to the basis of $F_4$.
\end{proof}

\section{Stratum-preserving homotopies on arbitrary connected Lie groups}\label{sec:puncture}

We now prove Theorem~\ref{thm:puncture} for an arbitrary connected Lie group $K$, without compactness assumptions and without invoking the shear realization of boundary turns.

\begin{proof}[Proof of Theorem~\ref{thm:puncture}]
If $n = 1$ or $K$ is abelian, Lemma~\ref{lem:normalize}(1) with $c = 2$ transforms $R$ by ordinary moves in $F_n$ into $R'$ whose word map on $K^n$ is already $\id_{K^n}$, for which the stationary homotopy suffices. Assume henceforth that $n \ge 2$ and $K$ is nonabelian.

Let $L = K/Z(K)$ and $\pi \colon K^n \to M \coloneqq L^n$ be the quotient map. Because $K$ is connected and nonabelian, $\mathfrak{z}(\Lie)$ cannot have codimension $0$ or $1$ in $\Lie$ (if $\Lie = \mathfrak{z}(\Lie) \oplus \R X_0$, all Lie brackets vanish), so $\dim L \ge 2$ and $d \coloneqq \dim M = n \dim L \ge 4$. Apply Lemma~\ref{lem:normalize} with $c > n \dim L$ to obtain $R' \in F_n^n$ with $R \AC R'$ in $F_n$ and $R'(x) = x\,\delta(\pi(x))$, where $\delta \colon M \to K^n$ is smooth with $\delta(1) = 1$ and based nullhomotopic on $(M,1) \to (K^n,1)$. Define the projected map $v \colon M \to M$ by $v(y) = y\,\pi(\delta(y))$. Note that $v(\pi(x)) = \pi(R'(x)) = R'_L(\pi(x))$ evaluates the word tuple $R'$ in $L$. Because $\ncl{R'} = \ncl{R}$ in $F_n$, solutions of $v(y) = 1$ in $M = L^n$ are precisely the generator tuples of homomorphisms $H_R \to L = K/Z(K)$, so our hypothesis gives
\begin{equation}\label{eq:proj-singleton}
  v^{-1}(1) = \{1\} \subseteq M.
\end{equation}
Moreover, because $R'$ has exponent matrix $I_n$, differentiating $R'(x) = x\,\delta(\pi(x))$ at $1 \in K^n$ gives $I_{n \dim K} = I_{n \dim K} + d\delta_1 \circ d\pi_1$; since $\pi$ is a submersion, $d\delta_1 = 0$.

Choose small exponential charts around $1 \in M$ and $1 \in K^n$ so that for $y = \exp_M(V)$ ($|V| < r_0$), $\Delta(V) \coloneqq \log_{K^n}\delta(\exp_M(V))$ satisfies $|\Delta(V)| \le C_1 |V|^2$ by Taylor's theorem ($D\Delta(0) = 0$). Let $\chi_0 \colon \R^d \to [0,1]$ be a smooth radial cutoff vanishing for $|\xi| \le 1/2$ and equal to $1$ for $|\xi| \ge 1$. For $\rho \in (0, r_0/2)$ and $s \in [0,1]$, set $\lambda_\rho(V,s) = (1-s) + s\chi_0(V/\rho) \in [0,1]$ and define $\delta^{(s)}(y) = \exp_{K^n}\bigl(\lambda_\rho(V,s)\Delta(V)\bigr)$ for $y = \exp_M(V)$ with $|V| \le \rho$, and $\delta^{(s)}(y) = \delta(y)$ outside. Because $|\lambda_\rho(V,s)\Delta(V)| \le C_1 |V|^2$ uniformly in $s \in [0,1]$ and $\rho$, smooth multiplication in the chart of $M$ gives $\log_M\bigl(y\,\pi(\delta^{(s)}(y))\bigr) = V + R(V,s)$ with $|R(V,s)| \le C_2 |V|^2$ independent of $s$ and $\rho$. Fixing $\rho < \min\{r_0/2, (2C_2)^{-1}\}$ ensures $\bigl|\log_M\bigl(y\,\pi(\delta^{(s)}(y))\bigr)\bigr| \ge \frac{1}{2}|V| > 0$ for all $0 < |V| \le \rho$ and all $s \in [0,1]$, while outside the $\rho$-ball $y\,\pi(\delta^{(s)}(y)) = v(y) \neq 1$ by \eqref{eq:proj-singleton}. Thus the initial homotopy $H_{\mathrm{cut}}(x,s) = x\,\delta^{(s)}(\pi(x))$ fixes $Z(K)^n = \pi^{-1}(1)$ pointwise, preserves $K^n \setminus Z(K)^n$, and ends at $x\,\delta^{(1)}(\pi(x))$ where $\delta^{(1)} \equiv 1$ on the closed ball $B = \exp_M(\overline{B_{\rho/2}(0)})$.

Since $s \mapsto \delta^{(s)}$ is a pointed homotopy, $\delta^{(1)} \colon (M,1) \to (K^n,1)$ remains based nullhomotopic via some $\tilde{\delta}_t$ ($t \in [0,1]$, $\tilde{\delta}_0 = \delta^{(1)}$, $\tilde{\delta}_1 = 1$). Choose a smaller closed ball $B_1 = \exp_M(\overline{B_{\rho_1}(0)}) \subseteq \Int B$ ($0 < \rho_1 < \rho/2$) such that $\tilde{\delta}(B_1 \times [0,1])$ lies inside the exponential chart of $K^n$; contracting $\log_{K^n}\tilde{\delta}_t$ linearly to $0$ on $B_1 \times [0,1]$ (relative to $B_1 \times \{0,1\}$ and $\{1\} \times [0,1]$, where $\tilde{\delta}_t = 1$ already) and applying homotopy extension on $M \times [0,1]$ produces a homotopy $\delta_t \colon M \to K^n$ from $\delta^{(1)}$ to $1$ with $\delta_t(y) = 1$ for all $(y,t) \in B_1 \times [0,1]$. Set $P = M \setminus \Int B_1$ and $Y = M \setminus \{1\}$. On $W = P \times [0,1]$, $F(y,t) \coloneqq y\,\pi(\delta_t(y))$ maps $P \times \{0,1\}$ into $Y$ and satisfies $F(\omega, t) = \omega \in \bd B_1 \subseteq Y$ on $\bd B_1 \times [0,1]$. We construct a family $F_s \colon P \times [0,1] \to M$ ($s \in [0,1]$) with $F_0 = F$, $F_1(P \times [0,1]) \subseteq Y$, and $F_s = F$ on $P \times \{0,1\}$ in two cases:

\emph{Case 1: $M$ is noncompact.} Here $L$ is a noncompact connected Lie group, so the compact subgroup $K_L\le L$ of Lemma~\ref{lem:normalize} satisfies $\dim K_L \le \dim L - 1$ \cite[Theorem~6]{Iwasawa1949}. Hence $M = L^n$ deformation-retracts onto the compact manifold $K_L^n$ of dimension $n \dim K_L \le d - n \le d - 2$. Because $d \ge 4 \ge 3$, $P \hookrightarrow M$ induces $\pi_1(P) \xrightarrow{\cong} \pi_1(M)$, so every local coefficient system $\mathcal{A}$ on $P$ extends to $\widetilde{\mathcal{A}}$ on $M$. By collar excision and the exact sequence of $(M, B_1)$ with contractible $B_1 \cong D^d$, for $i \in \{d-1, d\}$ (so $i - 1 \ge d - 2 \ge 2 > 0$) we have
\[
  H^i(P, \bd B_1; \mathcal{A}) \cong H^i(M, B_1; \widetilde{\mathcal{A}}) \cong H^i(M; \widetilde{\mathcal{A}}) \cong H^i(K_L^n; \widetilde{\mathcal{A}}|_{K_L^n}) = 0.
\]
Suspending by $([0,1], \{0,1\})$ kills $H^d(W, \bd W; \mathcal{B}) = H^{d+1}(W, \bd W; \mathcal{B}) = 0$ for every local system $\mathcal{B}$ on $W$. Since $(M,Y)$ is $(d-1)$-connected ($d \ge 4$, so the path-fibration fibre is $(d-2)$-connected and simply connected) and $\dim W = d + 1$, $F$ lifts to $E_Y$ relative to all of $\bd W$, giving $F_s$ with $F_s(\omega,t) = \omega$ stationary on $\bd B_1 \times [0,1]$ as well.

\emph{Case 2: $M$ is compact.} Here $L$ is compact since $M=L^n$ is compact, and connectedness of $K$ identifies $L=K/Z(K)$ with $\Ad(K)\le\GL(\Lie)$; averaging an inner product on $\Lie$ over $\Ad(K)$ yields an $\Ad(K)$-invariant positive definite inner product, under which $\Lie = \mathfrak{z}(\Lie) \oplus \mathfrak{s}$ splits orthogonally into its center and a compact nonabelian semisimple ideal $\mathfrak{s} = \mathfrak{z}(\Lie)^\perp$ of dimension $\ge 3$. The adjoint action fixes the centre pointwise, and its restriction to $\mathfrak s$ has image the product of inner automorphism groups as in the proof of Theorem~\ref{thm:words}. Thus $L$ is a compact connected centerless semisimple Lie group, $d = n \dim L \ge 6$, $\pi_1(M)$ is finite, and $\pi_2(M) = 0$. Moreover, $F|_{P \times \{1\}}$ is the inclusion $P \hookrightarrow M$, which induces an isomorphism $\pi_1(P) \xrightarrow{\cong} \pi_1(M)$ (surjective with trivial perfect kernel). Lemmas~\ref{lem:modules} and~\ref{lem:boundary-toggle} applied to the single puncture $\{1\} \subseteq M$ and ball $B_1$ therefore provide a lift $\widetilde{F} \colon W \to E_Y$ agreeing with constant paths on $P \times \{0,1\}$ and using on $\bd B_1 \times [0,1]$ straight segments in the chart of $B_1$ from $\omega$ to an endpoint $\Phi(\omega,t) \in \bd B_1$ (with $\Phi(\omega,0) = \Phi(\omega,1) = \omega$). Setting $F_s(y,t) = \widetilde{F}(y,t)(s)$ satisfies $F_s(\omega,t) \in B_1$ for all $s \in [0,1]$ and $F_1(\omega,t) = \Phi(\omega,t) \in \bd B_1 \subseteq Y$.

In both cases, extend $F_s$ radially over $B_1 = \exp_M(\overline{B_{\rho_1}(0)})$ by coning in the logarithmic chart: for $0 \le r \le 1$ and $|\omega| = \rho_1$, set
\[
  F_s\bigl(\exp_M(r\omega), t\bigr) = \exp_M\Bigl(r\,\log_M F_s\bigl(\exp_M(\omega), t\bigr)\Bigr).
\]
This extension is continuous at $r = 0$ with $F_s(1_M, t) = 1_M$ for all $s,t \in [0,1]$. At $s = 0$ and at $t \in \{0,1\}$, $F_s(\exp_M(\omega), t) = \exp_M(\omega)$, so $F_s(y,t) = y = F(y,t)$ throughout $B_1$; at $s = 1$, $0 < r \le 1$ gives $\bigl|r \log_M F_1(\exp_M(\omega),t)\bigr| = r \rho_1 > 0$, so $F_1^{-1}(1_M) = \{1_M\} \times [0,1]$ on all of $M \times [0,1]$.

Finally, form the ratio homotopy $G_s(y,t) \coloneqq y^{-1} F_s(y,t) \colon M \times [0,1] \to M$ ($s \in [0,1]$). At $s = 0$, $G_0(y,t) = \pi(\delta_t(y))$ has the explicit lift $\delta_t(y) \in K^n$, and on the closed subcomplex $A_0 = (M \times \{0,1\}) \cup (\{1_M\} \times [0,1])$, $G_s$ is independent of $s$ (lifted stationarily by $\delta_t|_{A_0}$, which equals $\delta^{(1)}$ at $t = 0$ and $1_{K^n}$ on $(M \times \{1\}) \cup (\{1_M\} \times [0,1])$). Because $\pi \colon K^n \to L^n$ is a smooth principal $Z(K)^n$-bundle and $A_0 \hookrightarrow M \times [0,1]$ is a CW cofibration, relative homotopy lifting of $G_s$ starting from $\delta_t$ and fixed on $A_0$ produces at $s = 1$ a map $\delta_* \colon M \times [0,1] \to K^n$ satisfying $\pi(\delta_*(y,t)) = y^{-1} F_1(y,t)$, $\delta_*(y,0) = \delta^{(1)}(y)$, $\delta_*(y,1) = 1_{K^n}$, and $\delta_*(1_M, t) = 1_{K^n}$. Setting $H_{\mathrm{main}}(x,t) = x\,\delta_*(\pi(x),t)$ satisfies $\pi(H_{\mathrm{main}}(x,t)) = F_1(\pi(x),t)$, so $H_{\mathrm{main}}(z,t) = z$ for $z \in Z(K)^n$ and $H_{\mathrm{main}}(x,t) \notin Z(K)^n$ whenever $x \notin Z(K)^n$. Prepending $H_{\mathrm{cut}}$ completes the proof.
\end{proof}

If one asks only for the restricted homotopy on $K^n \setminus Z(K)^n$ when $M = L^n$ is compact, an independent ends-only obstruction argument avoids Lemma~\ref{lem:boundary-toggle}(2) altogether:

\begin{proposition}[Direct ends-only proof on $K^n \setminus Z(K)^n$]\label{prop:ends-only}
In Case~2 of Theorem~\ref{thm:puncture} ($M = L^n$ compact), the restriction of $R'^{(1)}(x) = x\,\delta^{(1)}(\pi(x))$ to $K^n \setminus Z(K)^n$ is homotopic in $K^n \setminus Z(K)^n$ to $\id_{K^n \setminus Z(K)^n}$ by lifting $F \colon P \times [0,1] \to M$ relative only to $P \times \{0,1\}$, with no boundary-sphere insertion on $\bd B_1 \times [0,1]$.
\end{proposition}

\begin{proof}
Prescribing constant-path lifts to $E_Y$ only on $P \times \{0,1\}$, the interval suspension places the primary obstruction in
\[
 H^d\bigl(P \times [0,1], P \times \{0,1\}; F^*\pi_d(M,Y)\bigr) \cong H^{d-1}(P; \Z[\Gamma]),
\]
where $\Gamma = \pi_1(M)$. The restriction to $\bd B_1\times[0,1]$ already lifts by constant paths, as $F(\omega,t)=\omega\in Y$. Naturality therefore sends the primary obstruction to zero in $H^{d-1}(\bd B_1; \Z[\Gamma])$. In the exact sequence of $(P, \bd P) = (P, \bd B_1)$, the preceding relative group is $H^{d-1}(P, \bd P; \Z[\Gamma]) \cong H^{d-1}(\widetilde{P}, \bd \widetilde{P}; \Z) \cong H_1(\widetilde{P}; \Z) = 0$ (since deleting $|\Gamma|$ open $d$-balls with $d \ge 6$ from simply connected $\widetilde{M}$ leaves $\widetilde{P}$ simply connected), so restriction is injective and the primary obstruction vanishes. The secondary obstruction group is $H^d(P; \F_2[\Gamma]) \cong H^d(\widetilde{P}; \F_2) \cong H_0(\widetilde{P}, \bd \widetilde{P}; \F_2) = 0$ because $\widetilde{P}$ is connected and $\bd \widetilde{P} \neq \emptyset$. Lifting $y^{-1} F_s(y,t)$ along $\pi$ relative to $P \times \{0,1\}$ yields a homotopy $H_P$ in $\pi^{-1}(Y) = K^n \setminus Z(K)^n$ from $R'^{(1)}|_{\pi^{-1}(P)}$ to $\id_{\pi^{-1}(P)}$. Lifting the outward radial deformation retraction $\rho_u \colon Y \to Y$ onto $P$ across $\pi$ to a strong deformation retraction $\widetilde{\rho}_u$ of $\pi^{-1}(Y)$ onto $\pi^{-1}(P)$, the three-stage concatenation $R'^{(1)}(\widetilde{\rho}_u(x)) \leadsto H_P(\widetilde{\rho}_1(x),t) \leadsto \widetilde{\rho}_{1-u}(x)$ provides the homotopy on $K^n \setminus Z(K)^n$. (Note that because $\pi^{-1}(Y)$ deletes all of $Z(K)^n$, this ends-only argument does not by itself preserve nonidentity central points on $K^n \setminus \{1\}$, for which the full homotopy of Theorem~\ref{thm:puncture} is needed.)
\end{proof}

\begin{remark}[Failure of the singleton-fibre criterion on noncompact groups]\label{rem:noncompact-counter}
Compactness of $K$ in condition~(d) of Theorem~\ref{thm:words} cannot be omitted: for $n = 1$, the additive group $K = (\R, +)$, and $R = (x_1^2)$ (written additively as $t \mapsto 2t$), the zero fibre $R^{-1}(0) = \{0\}$ is a singleton, yet conjugation is trivial in abelian $C(\R,\R)$ and row inversion produces only $\pm 2t$ (and $\pm t$ from $\id_\R$), so $R \not\AC \id_\R$ in $C(\R,\R)$. Here $|\det E| = 2 \neq 1$, violating condition~(c).
\end{remark}

\section{Frozen donors, representation families, and simple-homotopy signs}\label{sec:frozen}

The global sufficiency proofs of Theorems~\ref{thm:words} and~\ref{thm:criterion} rely crucially on allowing every row to move (compare the temporary donor translation in Lemma~\ref{lem:open}). When even a single donor row is held fixed, infinitely many Andrews--Curtis classes can survive inside $C(T,K)$ and $C^\infty(T,K)$.

Fix $K = \SU(2)$, identify $K$ with the unit quaternions and $\Lie = \mathfrak{su}(2)$ with the oriented Euclidean space of imaginary quaternions $\R^3$, let $r \ge 2$, set $m = 3r \ge 6$, and fix once and for all a constant $\epsilon \in (0, \pi/2)$ and a unit vector $v \in \R^3$. For each integer $k \ge 0$, put $T_k = D^m \times K^k$, writing $x \in D^m$ for the disk coordinate and $t = (t_1,\dots,t_k) \in K^k$ for the last $k$ coordinate projections. Let $\mathcal{A}_m$ denote the set of all smooth maps $a = (a_1,\dots,a_r) \colon D^m \to (\R^3)^r = \R^m$ satisfying $|a(x)| \le 1$ on $D^m$ and $a(\bd D^m) \subseteq \R^m \setminus \{0\}$. Define $b \colon T_k \to K$ and, for each $a \in \mathcal{A}_m$, $U_a \colon T_k \to K^{r+k}$ by
\begin{equation}\label{eq:disk-family}
  \begin{aligned}
    b(x,t) &= \exp\bigl(\epsilon(1 - |x|^2)v\bigr), \\
    U_a(x,t) &= \bigl(\exp(\epsilon a_1(x)),\dots,\exp(\epsilon a_r(x)), t_1,\dots,t_k\bigr),
  \end{aligned}
\end{equation}
and let $\nu(a) \in \Z$ denote the topological degree of $S^{m-1} \to S^{m-1}$, $x \mapsto a(x)/|a(x)|$.

\begin{proposition}[Frozen versus movable donor on $D^{3r} \times \SU(2)^k$]\label{prop:fixed-donor}
Fix $r \ge 2$, $k \ge 0$, and $\epsilon \in (0,\pi/2)$ in \eqref{eq:disk-family}.
\begin{enumerate}
  \item If all $1 + r + k$ rows may move, then $(b, U_a) \pairmove (b, U_{a'})$ in $C^\infty(T_k, K)$ for all $a, a' \in \mathcal{A}_m$.
  \item Hold the first row $b$ fixed throughout every step. Then paired operations \eqref{eq:pair} in $C^\infty(T_k, K)$ (or in $C(T_k, K)$), allowing $b$ as a donor but never as a recipient, relate $(b, U_a)$ and $(b, U_{a'})$ if and only if $\nu(a) = \nu(a')$.
  \item Hold $b$ fixed and allow on the remaining $r + k$ rows all elementary Andrews--Curtis moves in $C(T_k, K)$ together with right or left multiplication by arbitrary continuous conjugates $g b^{\pm 1} g^{-1}$ ($g \in C(T_k, K)$). Then $U_a$ and $U_{a'}$ are equivalent if and only if $|\nu(a)| = |\nu(a')|$ (and smooth moves already suffice whenever $|\nu(a)| = |\nu(a')|$).
  \item Every integer occurs as $\nu(a)$ for $a \in \mathcal{A}_m$. Moreover, for $k = 0$ and every $a \in \mathcal{A}_m$, the entries of $(b, U_a)$ normally generate $C(D^m, K)$ (and $C^\infty(D^m, K)$).
\end{enumerate}
\end{proposition}

\begin{proof}
Because $0 < \epsilon < \pi/2$ and $|a(x)| \le 1$, each $\exp(\epsilon a_l(x))$ lies in the open hemisphere $\{\operatorname{Re}(q) > 0\} \subseteq \SU(2) \setminus \{-1\}$, hitting $+1$ if and only if $a_l(x) = 0$. On $\Int(D^m) \times K^k$, $0 < \epsilon(1 - |x|^2) < \pi/2$ forces $b(x,t) \notin \{\pm 1\}$; on $\bd T_k = S^{m-1} \times K^k$, $a(x) \neq 0$ forces at least one $\exp(\epsilon a_l(x)) \notin \{\pm 1\}$. Thus $(b, U_a)$ maps $T_k$ into $Y = K^{1+r+k} \setminus \{\pm 1\}^{1+r+k}$ for every $a \in \mathcal{A}_m$.

For~(1), linearly interpolate $b(x,t)$ to the constant noncentral function $\exp(\epsilon v)$ via $\exp\bigl(\epsilon((1-s)(1-|x|^2) + s)v\bigr)$ ($s \in [0,1]$), which is noncentral for $s>0$. At $s=0$ on the rim a moving row is noncentral. Next, while row~$1$ equals $\exp(\epsilon v) \notin \{\pm 1\}$, linearly interpolate $a$ to $a'$ in $\R^m$, and then deform $\exp(\epsilon v)$ back to $b$. Lemma~\ref{lem:open}(1) yields $(b, U_a) \pairmove (b, U_{a'})$ in $C^\infty(T_k, K)$.

When $b$ is frozen, $b|_{\bd T_k} \equiv 1$. Every map $w \colon (T_k, \bd T_k) \to (K^{r+k}, K^{r+k} \setminus \{1\})$ has a well-defined integral local degree $\deg(w, 1) \in \Z$ determined by $w^* o \in H^{m+3k}(T_k, \bd T_k; \Z) \cong \Z$ (for fixed product orientations on $T_k$ and $K^{r+k}$, where $o \in H^{m+3k}(K^{r+k}, K^{r+k} \setminus \{1\}; \Z)$ is the local orientation generator). By chart excision and K\"unneth multiplication with $\id_{K^k}$, $\deg(U_a, 1) = \nu(a)$. In any paired operation on the moving rows (including $b$ as donor), interpolating $p_s$ from $p$ to $q$ produces a homotopy $w_s$ on $T_k$; because $b|_{\bd T_k} \equiv 1$ and paired moves preserve centrality reversibly, $w_s(\bd T_k) \subseteq K^{r+k} \setminus \{1\}$ throughout if $w_0(\bd T_k) \subseteq K^{r+k} \setminus \{1\}$, preserving $\deg(w, 1) \in \Z$. Under the broader frozen moves of~(3), row multiplication $w_i \mapsto w_i w_j$ ($i \neq j$) is a diffeomorphism of $(K^{r+k}, K^{r+k} \setminus \{1\})$ of Jacobian determinant $+1$ at $1$, while row inversion ($-I_3$ on one factor, determinant $(-1)^3 = -1$) and row transposition (determinant $(-1)^9 = -1$) are diffeomorphisms preserving $1$ up to sign, hence preserving $|\deg(w,1)|$. For conjugation of row $i$ by any $g \in C(T_k, K)$, consider $\Theta, \pr_1 \colon (K^{r+k}, K^{r+k} \setminus \{1\}) \times K \to (K^{r+k}, K^{r+k} \setminus \{1\})$, where $\Theta(w,z)$ conjugates $w_i$ by $z$; by the relative K\"unneth theorem, since $H^q(K^{r+k}, K^{r+k} \setminus \{1\}; \Z) = 0$ for $q < m + 3k$, restriction to $(K^{r+k}, K^{r+k} \setminus \{1\}) \times \{1\}$ is an isomorphism on $H^{m+3k}$, where $\Theta$ and $\pr_1$ coincide, so $\Theta^* o = \pr_1^* o$ and conjugation preserves $\deg(w,1)$ (compare the mod-two calculation in \cite[Proposition~4.3, p.~7]{SC2026}). Finally, for a donor factor $g b^{\pm 1} g^{-1}$, scaling $b_s(x,t) = \exp\bigl(s\epsilon(1-|x|^2)v\bigr)$ ($s \in [0,1]$) keeps $b_s|_{\bd T_k} \equiv 1$, homotoping $w_i(g b^{\pm 1} g^{-1})$ to $w_i$ as maps of pairs $(T_k, \bd T_k) \to (K^{r+k}, K^{r+k} \setminus \{1\})$ and preserving $\deg(w,1)$.

Conversely, if $\nu(a) = \nu(a')$, Hopf's degree theorem supplies a homotopy $S^{m-1} \times [0,1] \to \overline{B_1(0)} \setminus \{0\}$ between $a|_{S^{m-1}}$ and $a'|_{S^{m-1}}$ (radially scaling within $\overline{B_1(0)} \setminus \{0\}$ to unit vectors and back). Extending the resulting map on $\bd(D^m \times [0,1])$ continuously into the closed unit ball $\overline{B_1(0)}$ over $D^m \times [0,1]$ (for instance by radial coning from $(0, 1/2) \in D^m \times [0,1]$ to $0 \in \overline{B_1(0)}$) while holding $b$ and $t_1,\dots,t_k$ stationary produces a homotopy from $(b, U_a)$ to $(b, U_{a'})$ inside $Y$ (since $b \notin \{\pm 1\}$ on $\Int(D^m) \times K^k$ and the boundary values remain nonzero of norm $\le 1$). Because $r \ge 2$ rows are free to move, Lemma~\ref{lem:open}(2) yields $(b, U_a) \pairmove (b, U_{a'})$ in $C^\infty(T_k, K)$ with $b$ held fixed, proving~(2). If instead $\nu(a) = -\nu(a')$, inverting the first moving row replaces $a_1$ by $-a_1 \in \overline{B_1(0)}$, reversing $\nu(a)$ to $\nu(a')$ and reducing to~(2), which proves~(3).

For~(4), writing $D^m \subseteq \C \oplus \R^{m-2}$, the maps $(z,w) \mapsto (z^j, w)$, $(z,w) \mapsto (\bar{z}^j, w)$ ($j \ge 1$), and $(z,w) \mapsto (1,0)$ lie in $\mathcal{A}_m$ and realize every integer degree $\nu \in \Z$. At $k = 0$, $(b, U_a)$ is nowhere simultaneously central on $D^m$, so the local-product and partition-of-unity argument of Lemma~\ref{lem:open} (with no recipient restriction) shows that the normal closure of $(b, U_a)$ in $C(D^m, K)$ (or $C^\infty(D^m, K)$) contains an open neighborhood of the constant map $1$; because $D^m$ is contractible and $K$ is connected, every element of $C(D^m, K)$ (or $C^\infty(D^m, K)$) is joined to $1$ by a path and therefore factors into finitely many elements from that neighborhood.
\end{proof}

\begin{remark}[Comparison with Sadofschi Costa's figure-eight family]\label{rem:costa}
The same dichotomy between frozen and released background relations illuminates Sadofschi Costa's representation family \cite[\S4, (3)--(7), pp.~5--6]{SC2026}. Set $U(x,y) = xyx^{-1}y^{-1}xy^{-1}x^{-1}yx$ and $M_k = \SO(3) \times D^2 \times S^1 \times \SU(2)^k$ ($\dim M_k = 6 + 3k$), and let $a,b,c,d \colon M_k \to \SU(2)$ and the spare coordinate projections $t=(t_1,\dots,t_k) \colon M_k \to \SU(2)^k$ be the smooth maps defined in \cite[(7), p.~6]{SC2026}. Everywhere on $M_k$, the second relation $U(c,d)d^{-1} = 1$ holds identically, while $\beta \coloneqq U(a,b)b^{-1} \colon M_k \to \SU(2)$ factors through $D^2$ and equals $1$ on $\bd M_k$ \cite[Lemma~4.1, pp.~5--6]{SC2026}, hence contracts rel $\bd M_k$ since $\pi_2(\SU(2)) = 0$. Compare the two $(3+k)$-tuples
\[
  \mathcal{T}_1 = (\beta,\, abc^{-1},\, bd^{-1},\, t), \qquad
  \mathcal{T}_2 = (\beta,\, b,\, d,\, t)
\]
in $C^\infty(M_k, \SU(2))$. When $\beta$ is held fixed, the argument of Proposition~\ref{prop:fixed-donor}(3) shows that the absolute integral degree over $1 \in \SU(2)^{2+k}$ is invariant under all continuous Andrews--Curtis moves on the last $2+k$ rows together with donor multiplications by conjugates of $\beta^{\pm 1}$. By the unique regular zero calculation in the \emph{proof} of Sadofschi Costa's mod-two result \cite[Proposition~5.1, pp.~8--9]{SC2026}, $(abc^{-1}, bd^{-1}, t)$ has a unique zero on $M_k$, lying in $\Int(M_k)$ with invertible differential, so its absolute integral degree is $1$, whereas $b$ never takes the value $1$ on $M_k$, so $(b, d, \tilde{t})$ has degree $0$ for any continuous $\tilde{t} \colon M_k \to \SU(2)^k$; hence the two moving tuples remain inequivalent in $C(M_k, \SU(2))$ while $\beta$ is frozen. The first count uses precisely the spare projections shown. To see why the proof gives an integral absolute degree, the trace coordinates of \cite[(3)--(9)]{SC2026} force the disk pair $(s,s^2-s)$ and the rim pair $(s,s)$. The rim equation is $s^3-2s^2-s+1=0$. Its three simple roots lie in $(-1,0),(0,1),(2,3)$ by sign changes. The constraints $s<1$ and $s(s-2)\le0$ select only the middle root, strictly inside the disk constraint. Formula (4) there recovers the parameters and two independent imaginary vectors determine the rotation. In the differential kernel the two rim variations are equal, so simplicity forces both to vanish. The disk variations and the infinitesimal rotation then vanish too. Taking the product with the identity preserves this single regular zero.

If $\beta$ is released to move, then $\mathcal{T}_1 \pairmove \mathcal{T}_2$ in $C^\infty(M_k, \SU(2))$: projecting to $\SO(3) = \SU(2)/\{\pm 1\}$ shows via normal generation of $G = \langle a,b \mid U(a,b)=b \rangle * \langle c,d \mid U(c,d)=d \rangle$ by both $(abc^{-1}, bd^{-1})$ and $(b,d)$ \cite[Lemma~3.1, p.~4]{SC2026} and noncommutativity of $a,b$ on $D^2$ that neither $\mathcal{T}_1$ nor $\mathcal{T}_2$ ever hits $\{\pm 1\}^{3+k}$; each of $a,b,c,d$ misses $1 \in \SU(2)$ and is therefore nullhomotopic, homotoping both $\mathcal{T}_1$ and $\mathcal{T}_2$ to $(1,1,1,t)$ in $\SU(2)^{3+k}$; and retracting $D^2$ to $0$ reduces $M_k$ to a $(4+3k)$-dimensional manifold whose homotopy cylinder has dimension $5 + 3k < 9 + 3k = \dim \SU(2)^{3+k}$, avoiding $\{\pm 1\}^{3+k}$ by general position so Lemma~\ref{lem:open}(1) applies. Indeed, even algebraically inside $\widetilde{G} * F_k$, where $\widetilde{G} = \langle a,b,c,d \mid U(c,d)=d \rangle$ imposes only the relation satisfied everywhere on $M_k$, ordinary Andrews--Curtis moves reduce both released tuples to $(a,b,d,t)$. We use the elementary rule that a row can be changed to any value equal to it modulo the normal closure of the others, since its required right multiplier is a product of conjugates of the other rows and their inverses. Inversion of the recipient is allowed as well. Compare \cite[Remark~1.2 and Lemma~3.1, pp.~3--4]{SC2026}. Modulo $\ncl{abc^{-1}, bd^{-1}}_{\widetilde{G}}$, $c \equiv ab$ and $d \equiv b$ give $b \equiv U(ab,b) = U(a,b)b$, so $U(a,b) \equiv 1$, hence the first row can be replaced by $b^{-1}$ and inverted. Modulo that new row, $bd^{-1}$ can be changed to $d^{-1}$ and inverted. Then use $c = U(c,1) \equiv 1 \pmod{\ncl{b,d}_{\widetilde{G}}}$ to convert $abc^{-1}$ to $a$, while $\bigl(U(a,b)b^{-1}, b, d, t\bigr)$ reduces via $U(a,1)=a$ directly to $(a,b,d,t)$. (This function-group and one-relator comparison drops the identically trivial function $U(c,d)d^{-1} \equiv 1$ on $M_k$ and leaves Sadofschi Costa's two-relator relative theorem \cite[Theorems~A and~B]{SC2026} intact.)
\end{remark}

In both Proposition~\ref{prop:fixed-donor} and Remark~\ref{rem:costa}, the distinguishing local degree relies on a background relation that holds on $\bd T$ while failing in the interior of $T$. Our final result shows that if \emph{every} background relation of a subcomplex $L$ holds throughout the parameter space $T$, then no simple-homotopy equivalent pair of cell attachments over $L$ can be separated by the absolute local degree class at $1 \in K^r$.

\begin{proposition}[Global orientation sign under simple homotopy relative to $L$]\label{prop:simple-sign}
Let $L$ be a finite connected CW $2$-complex with fundamental group $G = \pi_1(L, x_0)$. Use a vertex as basepoint, transporting all words together along a path if necessary. For $r \ge 1$ and $U=(U_1,\dots,U_r), V=(V_1,\dots,V_r) \in G^r$, form $X_U$ and $X_V$ by attaching $r$ oriented $2$-cells to $L$ along based cellular loops reading $U$ and $V$ in the positive boundary orientations. Order the new cells as the corresponding tuples. Suppose there exists a simple-homotopy equivalence $f \colon X_V \to X_U$ satisfying $f|_L = \id_L$. Let $K$ be a connected Lie group with $\dim K \ge 1$, let $(T,A)$ be a compact CW pair, and let $\rho \colon T \to \Hom(G,K)$ be a continuous family of homomorphisms, inducing evaluation maps $u,v \colon T \to K^r$, $u_j(t) = \rho_t(U_j)$ and $v_i(t) = \rho_t(V_i)$. If $u(A) \subseteq K^r \setminus \{1\}$, then $v(A) \subseteq K^r \setminus \{1\}$, and for any local orientation generator $o \in H^{r\dim K}(K^r, K^r \setminus \{1\}; \Z) \cong \Z$,
\begin{equation}\label{eq:simple-sign}
  v^* o = \bigl(\det \varepsilon(C)\bigr)^{\dim K}\, u^* o = \pm u^* o \qquad \text{in } H^{r\dim K}(T, A; \Z),
\end{equation}
where $C \in \GL_r(\Z[\Pi])$ is the relative cellular degree-$2$ chain matrix of $f$ with those basis conventions over $\Pi = G/\ncl{U}_G$ and $\varepsilon \colon \Z[\Pi] \to \Z$ is the augmentation homomorphism.
\end{proposition}

\begin{proof}
Because $f \colon X_V \to X_U$ is a homotopy equivalence fixing $L$, the induced isomorphism $f_* \colon \pi_1(X_V, x_0) \to \pi_1(X_U, x_0)$ commutes with the quotient maps from $G = \pi_1(L, x_0)$, so $\ncl{V}_G = \ncl{U}_G$ with common quotient $\Pi = G/\ncl{U}_G$. For every $t \in T$, $\rho_t \in \Hom(G,K)$ kills $U_1,\dots,U_r$ if and only if $\ncl{U}_G \subseteq \ker \rho_t$, hence if and only if it kills $V_1,\dots,V_r$. Thus $D \coloneqq u^{-1}(1) = v^{-1}(1) \subseteq T \setminus A$, so $v(A) \subseteq K^r \setminus \{1\}$. If $D = \emptyset$, both $u^* o$ and $v^* o$ vanish. Assume $D \neq \emptyset$.

We use cellular representatives of the attaching loops. This entails no restriction. A based homotopy of an attaching map defines a comparison rel $L$ by using that homotopy on a collar of its disk and the new characteristic map on the remaining disk. The reverse construction is an inverse up to homotopy rel $L$, by cancelling the two collars. With matching lifts the relative degree matrix is the identity, so the torsion calculation below also gives simplicity of this comparison. A common change of basepoint conjugates all evaluated words at each parameter and does not change the local class, by the same product-pair argument as in Proposition~\ref{prop:fixed-donor}, using connectedness and orientation preservation. By cellular approximation rel $L$ \cite[Theorem~4.8, p.~349]{Hatcher2002}, replace $f$ by a cellular map $f' \colon X_V \to X_U$ homotopic to $f$ rel $L$. Choose one lift of $x_0$ and lift each characteristic disk from its marked boundary point there. Lifting $f'$ to universal covers $\widetilde{f}' \colon \widetilde{X}_V \to \widetilde{X}_U$ (which restrict to the identity on the common $\Pi$-cover $\widehat{L}$ of $L$) yields a chain map of short exact sequences of based finite free left $\Z[\Pi]$-chain complexes,
\[
  0 \longrightarrow C_*(\widehat{L}) \longrightarrow C_*(\widetilde{X}_V) \longrightarrow C_*(\widetilde{X}_V, \widehat{L}) \longrightarrow 0
\]
to its counterpart for $\widetilde{X}_U$. Because $\id_{C_*(\widehat{L})}$ and $\widetilde{f}'_*$ are chain homotopy equivalences, the relative map on $C_2(\cdot, \widehat{L}) \cong \Z[\Pi]^r$ (the sole nonzero relative degree) is a homology isomorphism and hence an invertible matrix $C = (C_{ij}) \in \GL_r(\Z[\Pi])$, defined in row convention $\widetilde{f}'_*(\tilde{e}_{V,i}^2) = \sum_{j=1}^r C_{ij} \tilde{e}_{U,j}^2$. By additivity of Whitehead torsion for short exact sequences of based chain complexes and vanishing of $\tau(\widetilde{f}'_*)$ and $\tau(\id_{C_*(\widehat{L})})$ \cite[Lemma~6.7(1) and Theorem~6.15(1), pp.~59, 66 of the seminar text]{KL2005}, the class $[C] \in \Wh(\Pi)$ vanishes.

Fix an interior point $y_j$ inside a small open disk $O_j$ in each attached $2$-cell $e_{U,j}^2$ of $X_U$. After a homotopy of each characteristic map $\Psi_i = f' \circ \Phi_{V,i} \colon (D^2, s_0) \to (X_U, x_0)$ rel $\bd D^2$ smoothly inside $\Psi_i^{-1}\bigl(\bigcup_j O_j\bigr)$ to make $\Psi_i$ transverse to $\{y_1,\dots,y_r\}$, remove small open disks $\Delta_{i,\ell} \subseteq \Int(D^2)$ around the finite preimages $p_{i,\ell} \in \Psi_i^{-1}(y_{j(i,\ell)})$ (of local orientation signs $\sigma_{i,\ell} \in \{+1,-1\}$), take the holes to map diffeomorphically onto small round disks in the target cells, join $s_0 \in \bd D^2$ to their rims by cyclically ordered arcs $\alpha_{i,\ell}$ disjoint except at $s_0$, and radially retract $X_U \setminus \{y_1,\dots,y_r\}$ onto $L$. Choose the rim endpoints on the rays retracting to the marked boundary points of the target characteristic disks. Thus the retracted arcs are based loops. Cutting the holed disk along the arcs reads its positive outer boundary as the ordered product of transported counterclockwise rims. Under this retraction $\alpha_{i,\ell}$ maps to an element $h_{i,\ell} \in G = \pi_1(L, x_0)$, giving in $G$ the exact factorization
\[
  V_i = \prod_{\ell=1}^{m_i} h_{i,\ell}\, U_{j(i,\ell)}^{\sigma_{i,\ell}}\, h_{i,\ell}^{-1},
  \qquad
  C_{ij} = \sum_{\ell :\, j(i,\ell)=j} \sigma_{i,\ell}\,\bar{h}_{i,\ell} \in \Z[\Pi],
\]
where lifting $\alpha_{i,\ell}$ from $\tilde{x}_0$ in $\widetilde{X}_U$ lands on the sheet $\bar{h}_{i,\ell} \cdot \tilde{e}_{U, j(i,\ell)}^2$.

Fix an exponential chart $W_0 = \exp_{K^r}(B_{\rho_0}(0)) \subseteq K^r$ around $1 \in K^r$, identifying $\Lie^r \cong \R^N$ ($N = r \dim K$). Near $D = u^{-1}(1)$, put $s(t) = \log_{K^r} u(t) = (s_1(t),\dots,s_r(t)) \in \Lie^r$. Since $\rho_t\bigl(h_{i,\ell} U_{j(i,\ell)}^{\sigma_{i,\ell}} h_{i,\ell}^{-1}\bigr) = \exp_K\bigl(\sigma_{i,\ell}\Ad_{\rho_t(h_{i,\ell})} s_{j(i,\ell)}(t)\bigr)$ and $\|\Ad_{\rho_t(h_{i,\ell})}\|$ is uniformly bounded on compact $T$, smooth multiplication gives $\log_K v_i(t) = \sum_{j=1}^r B_{ij}(t) s_j(t) + O(\|s(t)\|^2)$ uniformly near $D$, where $B_{ij}(t) = \sum_{\ell:\,j(i,\ell)=j} \sigma_{i,\ell}\Ad_{\rho_t(h_{i,\ell})} \in \End_\R(\Lie)$. At every $t \in D$, $\rho_t$ factors through a homomorphism $\bar{\rho}_t \colon \Pi \to K$, so $\gamma \mapsto \Ad_{\bar{\rho}_t(\gamma)}$ extends to a unital ring homomorphism $\Phi_t \colon \Z[\Pi] \to \End_\R(\Lie)$ sending $C \in \GL_r(\Z[\Pi])$ to $B(t) \in \GL(\Lie^r)$ without transposition (since left $\Z[\Pi]$-linearity composes row matrices as $(CD)_{ik} = \sum_j C_{ij} D_{jk}$). Because $[C] = 0 \in \Wh(\Pi)$, for some $q \ge r$ the stabilization $C \oplus I_{q-r} \in \GL_q(\Z[\Pi])$ factors into elementary transvections and a single diagonal unit $\diag(\varepsilon_0 \gamma_1, 1, \dots, 1)$ ($\varepsilon_0 \in \{\pm 1\}$, $\gamma_1 \in \Pi$), where applying $\varepsilon \colon \Z[\Pi] \to \Z$ identifies $\varepsilon_0 = \det \varepsilon(C)$. Applying $\Phi_t$ maps elementary transvections to determinant-$1$ block transvections on $\Lie^q$, while connectedness of $K$ forces $\det(\Ad_g) > 0$ for every $g \in K$; hence $\sgn \det B(t) = \sgn \det(\varepsilon_0 \Ad_{\bar{\rho}_t(\gamma_1)}) = \varepsilon_0^{\dim K} = (\det \varepsilon(C))^{\dim K}$ at every $t \in D$.

By continuity of $B(t)$ and compactness of $D$, choose open neighborhoods $D \subseteq V_0 \subseteq \overline{V_0} \subseteq V_1 \subseteq T \setminus A$ and $c_0 > 0$ such that on $V_1$, $u(V_1), v(V_1) \subseteq W_0$, $|B(t)\xi| \ge c_0|\xi|$ for all $\xi \in \R^N$ with $V_1$ also chosen so that $\sgn \det B(t) = (\det \varepsilon(C))^{\dim K}$ throughout it, and $|\log_{K^r} v(t) - B(t)s(t)| \le \frac{c_0}{2}|s(t)|$. Setting $Z = T \setminus V_0 \supseteq A$, both $u$ and $v$ map $Z$ into $K^r \setminus \{1\}$, so $(u,v)$ factors through $(T,A) \hookrightarrow (T,Z)$. Excising $T \setminus V_1 \subseteq T \setminus \overline{V_0} = \Int(Z)$ gives $H^N(T,Z;\Z) \xrightarrow{\cong} H^N(V_1, V_1 \setminus V_0; \Z)$. On $(V_1, V_1 \setminus V_0)$, straight-line interpolation $(1-\tau)\log_{K^r} v(t) + \tau B(t)s(t)$ ($\tau \in [0,1]$) has norm at least $\frac{c_0}{2}|s(t)| > 0$ on $V_1 \setminus V_0 \subseteq V_1 \setminus D$, homotoping $\log_{K^r} v$ to $B s$ as maps of pairs into $(\R^N, \R^N \setminus \{0\})$. Finally, the bundle automorphism $(t,\xi) \mapsto (t, B(t)\xi)$ of $V_1 \times (\R^N, \R^N \setminus \{0\})$ acts on every fibre $\{t\} \times (\R^N, \R^N \setminus \{0\})$ with degree $(\det \varepsilon(C))^{\dim K}$, hence multiplies the pullback of $o_{\R^N}$ in $H^N\bigl(V_1 \times (\R^N, \R^N \setminus \{0\}); \Z\bigr) \cong H^0(V_1;\Z) \otimes H^N(\R^N, \R^N \setminus \{0\}; \Z)$ by $(\det \varepsilon(C))^{\dim K}$. Pulling back along $(\id_{V_1}, s)$, the excision isomorphism, and $(T,A) \hookrightarrow (T,Z)$ yields \eqref{eq:simple-sign}.
\end{proof}

\section{Verification, reproducibility, and limits of descent}\label{sec:checks}

\subsection*{Where word parameters matter}
Theorem~\ref{thm:words} allows the history to depend on $K$. No single pattern of word conjugators across targets is produced. Proposition~\ref{prop:higman} rules out an unrestricted implication from the compact tests to ordinary or stable free-group equivalence. Its example does not normally generate $F_4$. Even allowing all connected Lie groups in Theorem~\ref{thm:puncture} cannot resolve this problem. For Higman's group the abelianization is trivial, and every homomorphism to $K/Z(K)$ is trivial by the linear argument in Corollary~\ref{cor:all-compact}.

On the normal-generation promise a different question remains. A word parameter, and even a pointwise limit of such parameters, takes value $1$ at the identity tuple. The local inverses in Section~\ref{sec:local} use constants $q_s$ which need not equal $1$. For instance, taking all $q_s=1$ in the shear proof would span only the infinitesimal adjoint algebra. This is a limitation of that construction. It cannot exclude a different history made of words.

Convergence of outputs also need not control even genuine word conjugators. In $\U(2)^2$ conjugate the first projection by $p_j(x_1,x_2)=x_1^j$ for $j\ge1$. Every output is the original tuple. For $i\ne j$ take $x_1=e^{\pi\mathrm i/|i-j|}I_2$ to see that $p_i,p_j$ have uniform operator-norm distance two. Also $x_1=e^{\pi\mathrm i/j}I_2$ tends to the identity while $p_j=-I_2$ there. Thus these parameters are neither equicontinuous nor uniformly precompact. No conclusion about the ordinary or stable conjecture, including the Akbulut--Kirby example $\mathrm{AK}(3)$, follows here.

\subsection*{Reproducing the finite checks}
For Example~\ref{ex:quaternions}, enumerate the four entries of a matrix in $\{0,\dots,4\}$, keeping determinant $1$ modulo $5$. For each ordered pair of the resulting $120$ matrices evaluate the two words modulo $5$ using the adjugate for inversion. Count simultaneous outputs in $\{I,-I\}$ and at $I$. For every central output apply \eqref{eq:central-shift} or try all four sign choices. The counts are $484$ and $121$, with one successful sign choice over each projective solution. The inverse exponent matrix accounts for the four-to-one ratio.

For a finite check of \eqref{eq:top-coinv}, take one basis vector per lift over each puncture. Over $\F_2$, impose the sums of pairs of consecutive basis vectors within each fibre. The quotient has one generator there, killed by adding one selected vector, unchanged by adding a sum of two. This tests the parity bookkeeping only. For Remark~\ref{rem:su2-span}, flatten the $72$ matrices into rows of length nine and row reduce over the rationals. For \eqref{eq:quarter-turn}, substitute $\tan(\theta/2)=1$ and halve the three coefficients before taking the fourth power. These elementary checks are independent of any formal proof of the topological statements.

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}